\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=25mm,headheight=15pt]{geometry}
\usepackage{microtype,booktabs,array,enumitem,xcolor,fancyhdr,needspace}
\usepackage[ruled,vlined]{algorithm2e}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,decorations.pathreplacing}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\definecolor{ink}{HTML}{183447}
\definecolor{accent}{HTML}{176B83}
\definecolor{pale}{HTML}{EDF4F6}
\usepackage[font=small,labelfont=bf]{caption}
\setlist{nosep,leftmargin=1.7em,topsep=4pt}
\fancypagestyle{maintext}{%
  \fancyhf{}
  \fancyhead[L]{\small An Optimal Deterministic Adversary for Sorting}
  \fancyhead[R]{\small\color{ink}Nicholas Nash}
  \fancyfoot[C]{\thepage}
  
}
\newcommand{\appendixnotice}{%
  {\small\color{red!70!black}This page contains raw, but Lean verified, AI generated results}%
}
\fancypagestyle{appendixpages}{%
  \fancyhf{}
  \fancyhead[C]{\appendixnotice}
  \fancyfoot[C]{\appendixnotice\\[3pt]\thepage}
  
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\hypersetup{pdftitle={An Optimal Deterministic Adversary for Sorting},pdfauthor={Nicholas Nash},pdfsubject={A deterministic sorting adversary with asymptotically optimal comparison lower bound}}
\title{An Optimal Deterministic Adversary for Sorting}
\author{Nicholas Nash\\[3pt]{\small\href{https://orcid.org/0009-0003-0475-7852}{ORCID: 0009-0003-0475-7852}}}
\date{8 November 2026}
\newcommand{\logtwo}{\log_2}
\begin{document}
\maketitle
\begin{abstract}
This paper describes an optimal \emph{deterministic}, polynomial-time adversary for
ordinary sorting. For any correct sorting algorithm, the adversary forces that
algorithm to make $(1-o(1))n\logtwo n$ comparisons. The best previously known
deterministic polynomial-time adversary forced $\frac{37}{64}n\logtwo n$ comparisons.
The adversary maintains a family of orders consistent with the answers so far,
using a hierarchy of directed acyclic graphs. Bounds on vertex degrees and directed
path lengths allow comparison answers to be chosen through deterministic
calculations on small graph neighborhoods.
\end{abstract}

\section*{Methodological disclosure}
The adversary and its analysis are due to AI (GPT 6 Astra).
The human author shaped the exposition and abstractions, and reviewed
the paper \emph{except for the appendices}.
A Lean formalization is available
\href{https://github.com/nicknash/sorting-adversary-proofs}{here}.
\section{Introduction}\label{sec:classical}

We consider comparison sorting of $n$ distinct labelled keys.\footnote{Throughout,
$\log$ denotes $\log_2$, and $\ln$ the natural logarithm. We assume $n\ge2$.} A sorting algorithm (or \textit{sorter}, for short)
chooses each pair using the answers to its earlier comparisons and must be
correct for every strict total order on the labels. A sorting adversary
supplies those answers as the comparisons arrive. The sorting adversary is \emph{legal} if
every finite sequence of its answers is consistent with at least one total
order. The adversary knows $n$ and sees the comparisons, but it need not inspect
the sorter that generates them.

The classical \emph{information-theoretic lower bound} (ITLB) shows that any sorter must perform
$\ceil{\log(n!)}=n\log n-O(n)$ comparisons in the worst
case~\cite[Section~5.3.1]{knuth}. This bound guarantees the existence of a hard input for every correct
sorter. Here the problem is to produce hard answers by
one \emph{deterministic, polynomial-time} adversary algorithm.

Kaplan, Zamir, and Zwick~\cite[Section~7]{kzz-min} ask whether an efficient
deterministic adversary can force $(1-\varepsilon)n\log n$ comparisons
for every $\varepsilon>0$ and all sufficiently large $n$.
The following theorem answers their question.

\begin{theorem}\label{thm:main}
There is a deterministic legal adversary, initialized using only $n$, that
uses polynomially many bit operations per query and forces every correct
sorter to make at least $(1-o(1))n\log n$ comparisons.
\end{theorem}
\begin{proof}
See Section~\ref{sec:runtime}.
\end{proof}

We refer to an adversary satisfying Theorem \ref{thm:main} as an \textit{optimal} adversary.
Without the restriction to polynomial-time, a deterministic optimal
adversary is immediate. With randomness, simple, polynomial-time adversaries achieve
optimality in both expectation and with high probability, just by generating random permutations.

\paragraph{Deterministic adversaries without the polynomial-time restriction}
If an adversary need not operate in polynomial-time, an optimal deterministic adversary is a simple book-keeping exercise.
The adversary must simply keep all total orders consistent with the answers so far. Each comparison
partitions them into two classes. The adversary answers so as to retain a larger class.
After $q$ comparisons, at least $n!/2^q$ orders remain, forcing
$q\ge\log(n!)$. This rule is deterministic, but enumerating its classes
may require factorial work. The total orders consistent with the answers
are the \emph{linear extensions} of the resulting partial order. Counting
these extensions exactly is $\#\mathrm P$-complete~\cite{brightwell}.

\paragraph{Deterministic adversaries in polynomial-time}
Kahn and Kim~\cite{kahn-kim} already give a deterministic polynomial-time
adversary for sorting with partial information. Starting from any given
partial order $P$, it answers comparisons online and forces
$\frac{1}{2}\log e(P)$ comparisons, where $e(P)$ is the number of linear
extensions of $P$, and thus $\frac{1}{2}n \log n-O(n)$ for ordinary sorting.
We note that, for ordinary sorting, the much simpler adversary of Brodal et al \cite{brodal} achieves the same guarantee.

\paragraph{With randomness}
If randomness is allowed, an optimal, polynomial-time adversary is a simple matter of generating
a single uniformly random permutation.
After choosing such a permutation the adversary simply answers from the ranks in that permutation.
For every fixed correct sorter, the usual comparison-tree argument gives
at least $\log(n!)$ comparisons in expectation and
$\log(n!)-O(\log n)$ comparisons with probability $1-o(1)$.

\paragraph{Randomized approximation of the number of linear extensions.}
Randomization also makes it possible to estimate how many linear extensions
remain after each possible answer. Given the current partial order $P$,
assign each label a real coordinate in $(0,1)$ and form the region
\[
K(P)=\{X\in(0,1)^n:X_i<X_j\text{ whenever }i<_Pj\}.
\]
Each allowed total order occupies volume $1/n!$ in the unit cube. Hence
$\vol(K(P))=e(P)/n!$~\cite{stanley}. The two possible answers to a comparison
cut this region into two parts, and their volumes are proportional to their
counts of allowed orders.
Dyer, Frieze, and Kannan~\cite{dfk} approximate these volumes in
randomized polynomial time, so randomness also lets the adversary
estimate which answer retains more orders.

\paragraph{Organization of this paper.}
To motivate our adversary, we describe the earlier adversaries of Brodal et al. \cite{brodal}, and Kaplan et al \cite{kzz} in Section \ref{sec:related-work}.
Section~\ref{sec:overview} describes how the adversary records comparisons
in directed acyclic graphs and uses calculations on small graph
neighborhoods to choose its answers. The key guarantees are stated there,
with proofs deferred.
Section~\ref{sec:potential} proves the comparison lower bound using the local
guarantees stated in Section~\ref{sec:overview}.
Section~\ref{sec:runtime} then spells out how to choose graph bounds as a function of $n$ to obtain polynomial running time.
Section~\ref{sec:consequences} states some immediate corollaries for sorting under partial information, as well as for efficient partial order production.

Lastly, the appendices prove the properties of \emph{order-restriction DAGs}
(defined in Section~\ref{sec:order-dags}) and the consistency of the tree
updates, and give the deterministic local calculations. Note that the
paper, \emph{except for the appendices}, has been reviewed by the author.
The proofs in the appendices remain raw AI-generated work.

\section{Related Work}\label{sec:related}\label{sec:related-work}

\subsection{Sorting with partial information}

Fredman~\cite{fredman} studied how closely sorting can approach the
information-theoretic lower bound when some orders have already been
excluded. For any nonempty family $\Gamma$ of permutations of $n$ items,
he showed that the unknown order can be identified using at most
$\log|\Gamma|+2n$ comparisons. In particular, if the available information
is a partial order $P$, this gives $\log e(P)+2n$ comparisons, where
$e(P)$ counts its linear extensions. The comparison bound is within an
additive $2n$ of the ITLB, but constructing the strategy requires
enumerative information about the possible orders and does not give a
polynomial-time algorithm for general partial orders~\cite[p.~390]{kahn-kim}.

Kahn and Kim~\cite{kahn-kim} later gave a deterministic polynomial-time
sorting algorithm using $O(\log e(P))$ comparisons. They also constructed
a deterministic polynomial-time adversary forcing $\Omega(\log e(P))$
comparisons. More recent work gives much faster algorithms for sorting
from supplied comparisons~\cite{haeupler-sorting,rutschmann-sorting}.
Our adversary faces the corresponding task of choosing
answers efficiently while forcing asymptotically the full ITLB for ordinary
sorting.

\subsection{Binary-tree adversaries}

Atallah and Kosaraju~\cite{atallah} gave an efficient sorting adversary with
a lower bound of $\tfrac12 n\log n$ comparisons. Related adversaries arose
in slightly different problems studied by Borodin, Guibas, Lynch, and
Yao~\cite{borodin}, Richards and Vaidya~\cite{richards}, and Brodal,
Chaudhuri, and Radhakrishnan~\cite{brodal}.
The binary-tree rule of Borodin et al. and Brodal et al. provides the
starting point for our construction.

Place every item at the root of an ordered binary tree. Items in disjoint
subtrees have the left-to-right order of those subtrees. A comparison changes
the placement as follows.
\begin{itemize}
\item If both items occupy the same node, move one to its left child and
the other to its right child, and answer accordingly.
\item If one item is at an ancestor of the other, move the higher item to
the child whose subtree does not contain the lower item.
\item If their nodes are unrelated by ancestry, answer from their
left-to-right order, without moving either item.
\end{itemize}
For a concrete example, start with $A,B,C,D$ at the root.
Answering $A<B$ moves $A$ to the left child and $B$ to the right, while
$C,D$ remain at the root. If the sorter next compares $A$ and $C$, the
ancestor rule moves $C$ to the right child and gives $A<C$.
Comparing $D$ and $B$ then moves $D$ to the left child and gives $D<B$.
The two children now contain $\{A,D\}$ and $\{B,C\}$.
A subsequent comparison of $D$ with $C$ is answered $D<C$ without moving
either item. The orders within $\{A,D\}$ and within $\{B,C\}$ remain
unresolved. Figure~\ref{fig:binary-example} shows the placements.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex,font=\small,
  group/.style={draw=ink!65,rounded corners=2pt,fill=pale,
                minimum height=7mm,minimum width=17mm}]
\begin{scope}[shift={(-3.4,0)}]
\node at (0,1.25) {After answering $A<B$};
\node[group] (root1) at (0,.5) {$C,\ D$};
\node[group] (left1) at (-1.3,-.75) {$A$};
\node[group] (right1) at (1.3,-.75) {$B$};
\draw[->] (root1)--(left1);
\draw[->] (root1)--(right1);
\end{scope}
\draw[->,thick,accent] (-.9,-.1)--(.9,-.1);
\begin{scope}[shift={(3.4,0)}]
\node at (0,1.25) {After also answering $A<C$ and $D<B$};
\node[circle,draw=ink,fill=white,minimum size=4mm] (root2) at (0,.5) {};
\node[group] (left2) at (-1.3,-.75) {$A,\ D$};
\node[group] (right2) at (1.3,-.75) {$B,\ C$};
\draw[->] (root2)--(left2);
\draw[->] (root2)--(right2);
\end{scope}
\end{tikzpicture}
\caption{The binary-tree adversary. The first comparison separates two
items at the same node. The next two comparisons each move an item from
an ancestor into the opposite child. In the final state, comparing $D$
with $C$ requires no movement.}
\label{fig:binary-example}
\end{figure}

Each comparison increases the sum of item depths by at most two.
At completion, occupied nodes must be distinct and unrelated by ancestry:
otherwise two represented items can occur in either relative order, leaving
an unresolved comparison. Associate the root with $(0,1)$, and associate
each child with the corresponding half of its parent's interval.
A node of depth $d_i$ therefore represents an interval of length $2^{-d_i}$.
At completion these intervals are disjoint, giving
\[
\sum_i2^{-d_i}\le1,
\qquad
2^{-\frac1n\sum_i d_i}\le\frac1n\sum_i2^{-d_i}\le\frac1n.
\]
Convexity gives the bound on $2^{-\frac1n\sum_i d_i}$. Hence $\sum_i d_i\ge n\log n$, and
at least $\tfrac12 n\log n$ comparisons are
necessary~\cite[Section~4.1]{brodal}.

The tree representation can settle relations that have never been queried.
For example, start again with four items at the root and answer $A<B$ and
$C<D$. Placing $A,C$ in the left child and $B,D$ in the right child also
commits the adversary to $A<D$ and $C<B$. Neither relation follows from
those two answers alone.

\subsection{The adversary of Kaplan, Zamir, and Zwick}

Kaplan, Zamir, and Zwick~\cite{kzz} use a four-child tree. Intermediate
states correspond to consecutive ranges of children, so an item can
narrow its range before entering a particular child. See Figure~\ref{fig:kzz-lattice}.

A key idea of this adversary is that a comparison between two items need not immediately cause them
to descend in the tree structure. Instead, pairs of items whose relative order is fixed can remain in the
same node.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex,font=\small,
  state/.style={draw=ink!65,rounded corners=2pt,fill=pale,
                minimum height=7mm,minimum width=15mm},
  leaf/.style={state,fill=white}]
\node[state] (n03) at (0,0) {$[0,3]$};
\node[state] (n02) at (-1.25,-1) {$[0,2]$};
\node[state] (n13) at (1.25,-1) {$[1,3]$};
\node[state] (n01) at (-2.5,-2) {$[0,1]$};
\node[state] (n12) at (0,-2) {$[1,2]$};
\node[state] (n23) at (2.5,-2) {$[2,3]$};
\node[leaf] (n0) at (-3.75,-3) {$0$};
\node[leaf] (n1) at (-1.25,-3) {$1$};
\node[leaf] (n2) at (1.25,-3) {$2$};
\node[leaf] (n3) at (3.75,-3) {$3$};
\foreach \a/\b in {n03/n02,n03/n13,n02/n01,n02/n12,n13/n12,n13/n23,n01/n0,n01/n1,n12/n1,n12/n2,n23/n2,n23/n3}
  \draw[->] (\a)--(\b);
\end{tikzpicture}
\caption{One step of the four-child tree in the adversary of Kaplan,
Zamir, and Zwick~\cite[Section~5]{kzz}. An intermediate node records a
range of possible children. An item at $[1,3]$ can still enter any of
children $1$, $2$, or $3$.}
\label{fig:kzz-lattice}
\end{figure}

Their analysis measures the sorters progress in terms of a suitably defined potential, our analysis is similar, although more involved.
The resulting lower bound of this adversary is $\frac{37}{64}n\log n$ comparisons, improving the earlier
$\frac12 n\log n$ bound.

\section{The new optimal adversary}\label{sec:overview}\label{sec:algorithm}

Kaplan, Zamir, and Zwick~\cite[Section~6]{kzz} suggest using continuous
intervals and retaining more complex dependencies between items.
We follow this direction by allowing DAGs of items at each tree node.
The main tasks are to choose answers using bounded neighborhoods and
to show that restoring the degree and path bounds requires few moves
overall.

\subsection{Order-restriction DAGs}\label{sec:order-dags}

An \emph{order-restriction DAG} $D$ consists of a directed acyclic graph
on a finite set $V$, together with an open interval
$(\ell_x,r_x)\subseteq(0,1)$ for each vertex $x$. Its \emph{feasible
assignments} are the points in
\begin{equation}\label{eq:node-region}
K(D)=\{X\in\R^V:\ell_x<X_x<r_x\text{ for every }x,
\quad X_x<X_y\text{ for every arc }x\to y\}.
\end{equation}
Assignments with distinct coordinates determine relative orders of the
vertices. For example, the arcs $a\to b$ and $a\to c$, with all three
intervals equal to $(0,1)$, allow both $a<b<c$ and $a<c<b$.
Write $V(D)=\vol K(D)$, taking $V(D)=1$ when $V$ is empty.

We call the intervals \emph{canonical} when each is the full range of
its coordinate in feasible assignments.

\subsection{A tree of order-restriction DAGs}

The core data structure of our adversary is a rooted tree. Each node $v$
stores an order-restriction DAG $D_v$, whose vertices are the items
recorded there. Figure~\ref{fig:overview-state} shows an example.

Each item has a record $(x,\ell_x,r_x)$ stored at exactly one node.
The label $x$ identifies the key. The variable $X_x$ describes its
position among the items and child anchors at that node. We call the
item \emph{free} there while this position remains variable.
The interval endpoints are \emph{dyadic rationals}, meaning that their
denominators are powers of two. The stored intervals are canonical.

An arc $x\to y$ in $D_v$ records a comparison answered $x<y$ between
items stored at $v$. A comparison between two free items contributes
at most one arc.

Initially the tree consists of just the root, containing all records
with bounds $\ell_x=0$ and $r_x=1$. The position variables $X_x$ are
unassigned, and the root's graph has no arcs.
Thus every assignment in $(0,1)^n$ is feasible, and every total order
can be obtained by assigning distinct positions.

Each child is attached to a fixed position $c\in(0,1)$ in its parent,
called its \emph{anchor}. A node has at most one child at each anchor.
For any feasible assignment at the parent, an item whose position is
below $c$ precedes the entire child subtree, and an item whose position
is above $c$ follows it. Subtrees of
different children are ordered by their anchors. All items of each child
subtree therefore occur consecutively in the resulting total order.
The child's order-restriction DAG describes the possible orders within this block,
using position variables in $(0,1)$.

\begin{center}
\begin{minipage}{\linewidth}
\captionsetup{hypcap=false}
\centering
\begin{tikzpicture}[>=Latex,font=\small,
  group/.style={draw=ink!65,rounded corners=2pt,fill=pale},
  item/.style={circle,draw=ink,fill=white,minimum size=6mm,inner sep=1pt}]
\draw[group] (-6.8,0) rectangle (6.8,4.7);
\node[font=\bfseries] at (0,4.35) {Root};
\node at (-3.8,3.85) {In-node DAG};
\node at (3.2,3.85) {Allowed intervals};
\draw[ink!20] (-.5,1.85)--(-.5,4.05);
\node[item] (oa) at (-5,2.7) {$a$};
\node[item] (ob) at (-2.5,3.3) {$b$};
\node[item] (oc) at (-2.5,2.1) {$c$};
\draw[->,thick,accent] (oa)--(ob);
\draw[->,thick,accent] (oa)--(oc);
\foreach \x/\label in {1/0,2.15/{1/4},3.3/{1/2},4.45/{3/4},5.6/1}
  \node[font=\scriptsize] at (\x,3.45) {$\label$};
\foreach \y/\label/\lo/\hi in {3.05/a/1/4.45,2.55/b/2.15/5.6,2.05/c/2.15/5.6}{
  \node[left] at (.65,\y) {$X_{\label}$};
  \draw[ink!25] (1,\y)--(5.6,\y);
  \draw[accent,very thick] (\lo,\y)--(\hi,\y);
  \draw[accent,fill=white] (\lo,\y) circle (1.7pt);
  \draw[accent,fill=white] (\hi,\y) circle (1.7pt);
}
\node at (0,1.6) {Child anchors in the root's unit interval};
\draw[thick] (-5.8,.7)--(5.8,.7);
\node[below] at (-5.8,.65) {$0$};
\node[below] at (5.8,.65) {$1$};
\fill (-2.9,.7) circle (2.3pt);
\fill (2.9,.7) circle (2.3pt);
\node[above=3pt] at (-2.9,.7) {$1/4$};
\node[above=3pt] at (2.9,.7) {$3/4$};
\draw[thick,ink!55] (-2.9,.7)--(-2.9,-.2)--(-3.55,-.9);
\draw[thick,ink!55] (2.9,.7)--(2.9,-.2)--(3.55,-.9);
\begin{scope}[shift={(-3.55,-.9)}]
\draw[group] (-3.25,-3) rectangle (3.25,0);
\node[font=\bfseries] at (0,-.35) {Child at $1/4$};
\node[font=\footnotesize] at (-1.9,-.85) {In-node DAG};
\node[font=\footnotesize] at (1.5,-.85) {Allowed intervals};
\draw[ink!20] (-.55,-1.1)--(-.55,-2.5);
\node[item] (op) at (-2.55,-1.7) {$p$};
\node[item] (oq) at (-1.25,-1.7) {$q$};
\draw[->,thick,accent] (op)--(oq);
\foreach \x/\label in {.4/0,2.8/1}
  \node[font=\scriptsize] at (\x,-1.25) {$\label$};
\foreach \y/\label/\lo/\hi in {-1.7/p/.4/2.8,-2.2/q/.4/2.8}{
  \node[left] at (.15,\y) {$X_{\label}$};
  \draw[ink!25] (.4,\y)--(2.8,\y);
  \draw[accent,very thick] (\lo,\y)--(\hi,\y);
  \draw[accent,fill=white] (\lo,\y) circle (1.7pt);
  \draw[accent,fill=white] (\hi,\y) circle (1.7pt);
}
\node[font=\footnotesize] at (0,-2.7) {Positions within this child};
\end{scope}
\begin{scope}[shift={(3.55,-.9)}]
\draw[group] (-3.25,-3) rectangle (3.25,0);
\node[font=\bfseries] at (0,-.35) {Child at $3/4$};
\node[font=\footnotesize] at (-1.9,-.85) {In-node DAG};
\node[font=\footnotesize] at (1.5,-.85) {Allowed intervals};
\draw[ink!20] (-.55,-1.1)--(-.55,-2.5);
\node[item] (orr) at (-2.55,-1.7) {$r$};
\node[item] (os) at (-1.25,-1.7) {$s$};
\draw[->,thick,accent] (orr)--(os);
\foreach \x/\label in {.4/0,2.8/1}
  \node[font=\scriptsize] at (\x,-1.25) {$\label$};
\foreach \y/\label in {-1.7/r,-2.2/s}{
  \node[left] at (.15,\y) {$X_{\label}$};
  \draw[accent,very thick] (.4,\y)--(2.8,\y);
  \draw[accent,fill=white] (.4,\y) circle (1.7pt);
  \draw[accent,fill=white] (2.8,\y) circle (1.7pt);
}
\node[font=\footnotesize] at (0,-2.7) {Positions within this child};
\end{scope}
\end{tikzpicture}
\captionof{figure}{A state of the adversary. Each large box is a tree node,
containing an order-restriction DAG, drawn as its arcs and allowed intervals.}
\label{fig:overview-state}
\end{minipage}
\end{center}

In the root of Figure~\ref{fig:overview-state}, the in-node DAG records $a<b$ and
$a<c$.
To read an order from this state, choose feasible positions at each node,
avoiding ties with other items or child anchors. List the items and anchors
from left to right, and recursively replace each anchor by its child's
order. For example, root positions
$(X_a,X_b,X_c)=(1/3,1/2,7/8)$ give
\[
p<q<a<b<r<s<c.
\]
Other feasible choices give other orders. The \emph{transcript} $\mathcal T$ is the sequence of answers so far. Our invariant is
that every represented order satisfies the transcript. The tree need not
represent every order that satisfies it.

\subsection{Answering a comparison}\label{sec:comparison}\label{sec:legal}

Algorithm~\ref{alg:compare} gives the comparison procedure. Its main
choice is delegated to \texttt{Select}, which encapsulates the key
algorithmic result of this paper.

\begin{algorithm}[H]
\caption{\texttt{Compare}$(A,B)$: answer a comparison query.}
\label{alg:overview-compare}\label{alg:compare}
\DontPrintSemicolon
\KwIn{Distinct item labels $A,B$ and the current adversary state.}
\KwOut{An answer $A<B$ or $B<A$, with the state updated.}
\If{fixed ranks have been chosen}{\Return their order of $A,B$\;}
\If{$|\mathcal T|=n\ceil{\log n}$}{
  Form the DAG of answers in $\mathcal T$ and choose a topological order, breaking ties by label\;
  Store its ranks and \Return their order of $A,B$\;
}
\While{true}{
  $v\gets$ the root\;
  \While{$A$ and $B$ lie in the same child subtree of $v$}{
    $v\gets$ that child\;
  }
  \If{$A$ and $B$ lie in different child subtrees of $v$}{
    $\mathit{answer}\gets$ the left-to-right order of their child anchors\;
    \textbf{break}\;
  }
  $\alpha,\beta\gets$ the coordinates or child anchors representing $A,B$ at $v$\;
  $r\gets$ \texttt{Select}$(D_v,\alpha,\beta)$\;
  \If{$r$ is an answer}{
    $\mathit{answer}\gets$ the corresponding order of $A,B$\;
    \textbf{break}\;
  }
  $(x,c)\gets r$\;
  \texttt{RefineAt}$(x,c)$\;
}
\If{at least one queried item is stored at $v$}{
  Store $\mathit{answer}$ as an arc in the graph at $v$ or as an interval bound\;
  \texttt{Normalize}$(D_v)$\;
}
Append $\mathit{answer}$ to $\mathcal T$\;
\texttt{Repair}$(v)$\;
\Return $\mathit{answer}$\;
\end{algorithm}

\subsubsection{Choosing an answer}\label{sec:selection}

\texttt{Select} uses deterministic estimates of the fractions of $K(D)$
retained by the two answers. It obtains these estimates by examining
bounded neighborhoods of the queried vertices in the DAG. The size of
each neighborhood depends on vertex degree (the sum of its in-degree and out-degree) and
the length of the longest directed path in the DAG. We use one integer
$k$ to specify these bounds in Lemma~\ref{lem:local-routines}. Larger $k$ allows higher degrees
and longer paths, while the guaranteed retained fraction approaches
one half.

Algorithm~\ref{alg:select} gives the \texttt{Select} algorithm.
It calls \texttt{Enclose}, given in Algorithm~\ref{alg:finite-digits}.
\texttt{Enclose} returns a list whose entries give one interval $I_x$
for each queried coordinate $x$.

\begin{algorithm}[H]
\caption{\texttt{Select}$(D,\alpha,\beta)$: choose an answer or a position for refinement.}
\label{alg:select}
\DontPrintSemicolon
\KwIn{A canonical order-restriction DAG $D$ and a query between two distinct coordinates or between a coordinate and a dyadic constant.}
\KwOut{An answer $\alpha<\beta$ or $\beta<\alpha$, or a pair $(x,c)$.}
$T\gets$ the queried coordinates\;
$\mathcal L\gets$ \texttt{Enclose}$(D,T)$\;
In every entry, use $[t,t]$ for a queried constant $t$\;
$p\gets$ the fraction of entries with $\max I_\alpha<\min I_\beta$\;
$q\gets$ the fraction of entries with $\max I_\beta<\min I_\alpha$\;
\If{$\max(p,q)\ge 1/2-1/(100k)$}{
  \lIf{$p\ge q$}{\Return $\alpha<\beta$}
  \Return $\beta<\alpha$\;
}
$x\gets$ the smallest label in $T$\;
$W_x\gets r_x-\ell_x$\;
$h\gets$ the largest power of two at most $W_x/2$\;
$c\gets h\left\lceil(\ell_x+W_x/4)/h\right\rceil$\;
\Return $(x,c)$\;
\end{algorithm}

To state the guarantee provided by \texttt{Select}, let $f_x$ be the
density of $X_x$ under a uniform feasible assignment in $K(D)$. Explicitly,
\begin{equation}\label{eq:coordinate-density}
f_x(c)=\frac{\vol_{|V|-1}\bigl(K(D)\cap\{X_x=c\}\bigr)}{V(D)}.
\end{equation}
The numerator is the volume of the section $X_x=c$, measured in the
remaining $|V|-1$ coordinates.

The following lemma expresses the key idea: either we answer while retaining nearly
half the feasible volume, mirroring the ideal adversary, or we identify a
refinement that greatly increases the product of the node volumes
(Lemma~\ref{lem:section-volume}).

\begin{lemma}[Local selection]\label{lem:local-routines}
Let $k\ge64$ be an integer and $D$ an order-restriction DAG with canonical dyadic intervals,
$V(D)>0$, degree at most $k$, and directed paths of at most $2^{k+1}$
vertices. Algorithm~\ref{alg:select} returns one of the following:
\begin{enumerate}
\item An answer retaining at least $1/2-1/(100k)$ of $V(D)$.
\item A queried coordinate $x$ and a dyadic $c\in(\ell_x,r_x)$ with
$f_x(c)>2^k$.
\end{enumerate}
The calculation is deterministic and uses only the graph and interval
bounds within a distance of the queried coordinates depending only on $k$.
\end{lemma}
\begin{proof}
See Appendices~\ref{sec:oracle} and~\ref{app:execution}.
\end{proof}

\begin{proof}[Proof idea for Lemma~\ref{lem:local-routines}]
We sketch the enclosing-interval construction behind \texttt{Select}'s
probability estimates. Pass through the vertices in topological order,
changing one position at a time. Its permitted range is determined by
the stored interval and the neighbors' positions. Split this range into
$S$ equal pieces, choose one, and move the position to the same relative
point in that piece.
For example, choosing the second quarter of $(0,1)$ sends a position
$u$ to $(1+u)/4$.

Run this procedure on two copies of the position vector, starting one
at all lower interval endpoints and the other at all upper endpoints.
At each step, use the same piece number in both copies, each within its
own permitted range.

For the proof, also consider a position vector $X$, initially uniform
in $K(D)$. At each update, choose a piece number
independently and uniformly, and use it in all three vectors.
The update preserves coordinatewise order, so $X$ stays between the two
endpoint copies (Figure~\ref{fig:local-enclosure}). It also preserves
the uniform distribution on $K(D)$: conditional on the other positions,
it sends a uniform position into a uniformly chosen equal piece.
This use of enclosing copies is related to sampling algorithms for
linear extensions~\cite[Section~4.2]{talvitie-counting}.

\begin{center}
\begin{minipage}{\linewidth}
\captionsetup{hypcap=false}
\centering
\begin{tikzpicture}[>=Latex,font=\small,
  enclosure/.style={accent,very thick},
  position/.style={circle,fill=ink,inner sep=1.7pt}]
\begin{scope}
\node at (2.4,1.1) {Before updates};
\foreach \name/\row/\point in {x/.4/3.36,y/-.45/1.2}{
  \node[left] at (-.15,\row) {$\name$};
  \draw[enclosure] (0,\row)--(4.8,\row);
  \draw[enclosure] (0,\row-.09)--(0,\row+.09);
  \draw[enclosure] (4.8,\row-.09)--(4.8,\row+.09);
  \node[position] at (\point,\row) {};
}
\draw[ink!45] (0,-1.05)--(4.8,-1.05);
\node[below] at (0,-1.05) {$0$};
\node[below] at (4.8,-1.05) {$1$};
\end{scope}
\draw[->,thick] (5.3,0)--(6.7,0);
\node[align=center,font=\footnotesize] at (6,.5) {Shared\\updates};
\begin{scope}[shift={(7.4,0)}]
\node at (2.4,1.1) {After updates};
\foreach \name/\row/\lo/\hi/\point in {x/.4/1.2/2.4/2.04,y/-.45/3.6/4.8/3.9}{
  \node[left] at (-.15,\row) {$\name$};
  \draw[ink!20] (0,\row)--(4.8,\row);
  \draw[enclosure] (\lo,\row)--(\hi,\row);
  \draw[enclosure] (\lo,\row-.09)--(\lo,\row+.09);
  \draw[enclosure] (\hi,\row-.09)--(\hi,\row+.09);
  \node[position] at (\point,\row) {};
}
\draw[ink!45] (0,-1.05)--(4.8,-1.05);
\node[below] at (0,-1.05) {$0$};
\node[below] at (4.8,-1.05) {$1$};
\node at (2.4,-1.8) {The intervals certify $X_x<X_y$.};
\end{scope}
\end{tikzpicture}
\captionof{figure}{Updating two unconstrained coordinates using four
pieces. All three copies choose the second piece for $x$ and the fourth
for $y$. The blue interval endpoints show the two enclosing positions
for each coordinate. The dots show one feasible assignment between them.
The resulting disjoint intervals certify $X_x<X_y$.}
\label{fig:local-enclosure}
\end{minipage}
\end{center}

Disjoint enclosing intervals determine the queried order, so narrow
intervals make the probability estimates useful. At a vertex with no
incoming arcs, choosing the first piece moves both endpoint copies
towards their common lower bound and reduces their separation.
The proof tracks how this shrinking passes through neighboring vertices.
The degree and path bounds control how many passes are needed to make
the queried intervals narrow for most choice sequences.

Within one pass, dependence on newly updated positions follows directed
paths. After a bounded number of passes, only a bounded neighborhood can
affect a queried interval. \texttt{Enclose} enumerates the update choices
there, and \texttt{Select} counts the entries that certify each comparison
answer. The density argument for the refinement alternative is left to
the full proof.
\end{proof}

Keeping nearly half the volume at each answer is the geometric counterpart
of keeping at least half the possible total orders.
Section~\ref{sec:potential} relates the node volumes to the number of
orders still possible. We use this count to prove that every correct
sorter must make at least $(1-o(1))n\log n$ comparisons.

\begin{algorithm}[H]
\caption{\texttt{Enclose}$(D,T)$: compute enclosing intervals for the queried coordinates.}
\label{alg:finite-digits}
\DontPrintSemicolon
\KwIn{An order-restriction DAG $D$ and a set $T$ of one or two queried coordinates.}
\KwData{Fixed neighborhood radius $\rho$, number of repetitions $t$, and power of two $S$ giving the number of update choices, chosen in Appendix~\ref{app:certificates}.}
\KwOut{A list of interval families $(I_x)_{x\in T}$.}
$R\gets$ vertices within distance $\rho$ of $T$, ignoring arc directions\;
$F\gets$ vertices at distance strictly less than $\rho$ from $T$\;
$\pi\gets$ a topological order of the DAG induced by $R$, breaking ties by label\;
$\mathcal L\gets$ the empty list\;
\ForEach{assignment $j_{z,s}\in\{0,\ldots,S-1\}$ for $z\in F$ and $1\le s\le t$}{
  $A_z\gets\ell_z$, $B_z\gets r_z$ for every $z\in R$\;
  \For{$s=1,\ldots,t$}{
    \ForEach{$z\in F$ in the order $\pi$}{
      \ForEach{$Y\in\{A,B\}$}{
        $L\gets\max(\{\ell_z\}\cup\{Y_u:u\to z\})$\;
        $U\gets\min(\{r_z\}\cup\{Y_u:z\to u\})$\;
        $Y_z\gets\bigl(Y_z+(S-1-j_{z,s})L+j_{z,s}U\bigr)/S$\;
      }
    }
  }
  Append $([A_x,B_x])_{x\in T}$ to $\mathcal L$\;
}
\Return $\mathcal L$\;
\end{algorithm}

\subsubsection{Moving an item into a child}\label{sec:overview-refine}

Instead of answering the query, \texttt{Select} may return a pair $(x,c)$
directing \texttt{Compare} to move item $x$ into the child anchored at $c$,
creating that child if necessary. We now describe this move and its effect
on feasible volume.

Algorithm~\ref{alg:restrict} fixes $X_x=c$ in the parent's order-restriction
DAG. Its call to \texttt{Normalize} (Algorithm~\ref{alg:normalize}) makes
the remaining intervals canonical without changing their feasible region
(Lemma~\ref{lem:normalization}).

\begin{algorithm}[H]
\caption{\texttt{Restrict}$(D,x,c)$: fix and remove a coordinate.}
\label{alg:restrict}
\DontPrintSemicolon
\KwIn{A canonical order-restriction DAG $D$ with $V(D)>0$, a vertex $x$, and $c\in(\ell_x,r_x)$.}
\ForEach{arc $y\to x$}{
  $r_y\gets\min(r_y,c)$\;
}
\ForEach{arc $x\to z$}{
  $\ell_z\gets\max(\ell_z,c)$\;
}
Delete $x$ and its incident arcs\;
\texttt{Normalize}$(D)$\;
\Return $D$\;
\end{algorithm}

\begin{algorithm}[H]
\caption{\texttt{Normalize}$(D)$: propagate the interval bounds.}
\label{alg:normalize}
\DontPrintSemicolon
\KwIn{An order-restriction DAG $D$.}
\ForEach{vertex $x$ in topological order}{
  $\ell_x\gets\max(\{\ell_x\}\cup\{\ell_y:y\to x\})$\;
}
\ForEach{vertex $x$ in reverse topological order}{
  $r_x\gets\min(\{r_x\}\cup\{r_y:x\to y\})$\;
}
\end{algorithm}

\Needspace{6\baselineskip}
\begin{lemma}[Coordinate restriction]\label{lem:interior}
Let $D$ be canonical with $V(D)>0$ and $c\in(\ell_x,r_x)$.
Then \textnormal{\texttt{Restrict}}$(D,x,c)$ represents the section
$X_x=c$ of $K(D)$, and
\begin{equation}\label{eq:restriction-volume}
V(\operatorname{Restrict}(D,x,c))=V(D)f_x(c)>0.
\end{equation}
\end{lemma}
\begin{proof}
See Appendix~\ref{app:geometry}.
\end{proof}

Algorithm~\ref{alg:refine} uses this operation in the tree.
Figure~\ref{fig:overview-refine} illustrates a move into an existing child.

\begin{algorithm}[H]
\caption{\texttt{RefineAt}$(x,c)$: move an item into a child.}
\label{alg:refine}
\DontPrintSemicolon
\KwIn{A free item $x$, an interior anchor $c$, and the current adversary state.}
\KwOut{The updated state, with $x$ stored in a child of its former node.}
$v\gets$ the node storing $x$\;
$D_v\gets$ \texttt{Restrict}$(D_v,x,c)$\;
\If{$v$ has no child anchored at $c$}{
  Create a child of $v$ at $c$, with an empty order-restriction DAG\;
}
$u\gets$ the child of $v$ anchored at $c$\;
Insert $x$ into $D_u$ as an isolated vertex with record $(x,0,1)$\;
\end{algorithm}

\begin{center}
\begin{minipage}{\linewidth}
\captionsetup{hypcap=false}
\centering
\begin{tikzpicture}[>=Latex,font=\small,
  group/.style={draw=ink!65,rounded corners=2pt,fill=pale},
  item/.style={circle,draw=ink,fill=white,minimum size=6mm,inner sep=1pt}]
\begin{scope}[shift={(-3.2,0)}]
\node at (0,1.55) {Before refinement};
\draw[group] (-2.4,-.45) rectangle (2.4,1.2);
\node[item] (ra) at (-1.5,.65) {$a$};
\node[item] (rx) at (0,.65) {$x$};
\node[item] (rb) at (1.5,.65) {$b$};
\draw[->,thick,accent] (ra)--(rx);
\draw[->,thick,accent] (rx)--(rb);
\fill (0,-.15) circle (2pt) node[right=4pt] {anchor $c$};
\draw[thick,ink!55] (0,-.15)--(0,-1);
\draw[group] (-1.8,-2) rectangle (1.8,-1);
\node at (0,-1.3) {Existing child at $c$};
\node at (0,-1.7) {$z$ free};
\end{scope}
\draw[->,thick] (-.55,-.2)--(.55,-.2);
\begin{scope}[shift={(3.2,0)}]
\node at (0,1.55) {After fixing $X_x=c$};
\draw[group] (-2.4,-.45) rectangle (2.4,1.2);
\node[item] at (-1.5,.65) {$a$};
\node[item] at (1.5,.65) {$b$};
\node at (0,.65) {$X_a<c<X_b$};
\fill (0,-.15) circle (2pt) node[right=4pt] {anchor $c$};
\draw[thick,ink!55] (0,-.15)--(0,-1);
\draw[group] (-1.8,-2) rectangle (1.8,-1);
\node at (0,-1.3) {Same child at $c$};
\node at (0,-1.7) {$x,z$ free (no arc)};
\end{scope}
\end{tikzpicture}
\captionof{figure}{The two arc inequalities become bounds on the remaining parent
coordinates. The new coordinate of $x$ orders it within the child, where
both $x<z$ and $z<x$ remain possible. The anchor $c$ determines where
the child block lies among the parent items. The child's constraints
determine the possible orders within that block.}
\label{fig:overview-refine}
\end{minipage}
\end{center}

At an interior anchor, the old constraints allow $x$ immediately before
or after the existing child block. Both placements satisfy the transcript,
so no earlier answer compares $x$ with an item in that block. Thus $x$
can enter the child without contradicting any earlier answer
(Appendix~\ref{app:execution}). This move can allow orders previously
excluded by the tree, while preserving every answer in the transcript.

When \texttt{Select} returns $(x,c)$, \texttt{RefineAt} moves $x$ into
the child anchored at $c$. To measure the resulting change in volume
across the tree, write
$K_v=K(D_v)$, $V_v=V(D_v)$, and define
\begin{equation}\label{eq:Z}
Z=\prod_v V_v.
\end{equation}
Initially $Z=1$, and positive node volumes give $0<Z\le1$.
Each item has one coordinate, so the product region always has dimension
$n$. This volume is not by itself the fraction of total orders consistent
with the transcript, as we will see in Section~\ref{sec:potential}.
The following identity expresses the change in $Z$ using the density
$f_x$ of $X_x$ at the parent before refinement.

\begin{samepage}
\begin{lemma}[Refinement identity]\label{lem:section-volume}
Suppose every node region has positive volume. Let $Z_{\rm before}$ and
$Z_{\rm after}$ be the product volumes before and after refining $x$ at an
interior anchor $c$. Then
\begin{equation}\label{eq:refine}
\frac{Z_{\rm after}}{Z_{\rm before}}=f_x(c).
\end{equation}
\end{lemma}
\begin{proof}
See Appendix~\ref{app:execution}.
\end{proof}
\end{samepage}

\begin{samepage}
Fixing $X_x=c$ leaves a cross-section of the parent's feasible region
with volume $V(D)f_x(c)$. The item $x$ then leaves the parent and receives
a fresh coordinate in the child. This coordinate ranges independently
over $(0,1)$, contributing a factor of one to the child's volume.
All other node volumes are unchanged, so the product volume is
multiplied by $f_x(c)$.

\end{samepage}

\begin{samepage}
Figure~\ref{fig:section-volume} provides an example of the refinement operation.
The parent region $0<X_A<X_B<1$ has area $1/2$. Fixing
$X_A=1/4$ leaves the interval $X_B\in(1/4,1)$ of length $3/4$. The new
child coordinate $U_A\in(0,1)$ turns this interval into a rectangle of
area $3/4$. Refinement therefore multiplies $Z$ by $3/2$.
Both regions represent the order $A<B$. Replacing the fixed parent
coordinate by a fresh child coordinate gives the larger area.

\end{samepage}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=3.25cm,y=3.25cm,>=Latex,font=\small]
\begin{scope}
\node at (.5,1.38) {Before refinement};
\fill[pale] (0,0)--(0,1)--(1,1)--cycle;
\draw[ink!55] (0,0)--(1,1)--(0,1);
\draw[->] (0,0)--(1.12,0) node[right] {$X_A$};
\draw[->] (0,0)--(0,1.12) node[above] {$X_B$};
\draw[dashed,ink!60] (.25,0)--(.25,.25);
\draw[accent,very thick] (.25,.25)--(.25,1);
\node[below] at (.25,0) {$\frac14$};
\node[below left] at (0,0) {$0$};
\node[below] at (1,0) {$1$};
\node[left] at (0,1) {$1$};
\node at (.55,.83) {area $\frac12$};
\end{scope}
\draw[->,thick] (1.2,.53)--(1.63,.53);
\node[above] at (1.415,.56) {refine $A$};
\begin{scope}[shift={(1.9,0)}]
\node at (.5,1.38) {After refinement};
\fill[pale] (0,.25) rectangle (1,1);
\draw[ink!55] (0,.25)--(1,.25)--(1,1)--(0,1);
\draw[->] (0,0)--(1.12,0) node[right] {$U_A$};
\draw[->] (0,0)--(0,1.12) node[above] {$X_B$};
\node[below left] at (0,0) {$0$};
\node[left] at (0,.25) {$\frac14$};
\node[below] at (1,0) {$1$};
\node[left] at (0,1) {$1$};
\node at (.5,.65) {area $\frac34$};
\end{scope}
\end{tikzpicture}
\caption{The highlighted section of the triangle has length $3/4$.
Replacing the fixed parent coordinate by a fresh unit coordinate in the
child gives the rectangle on the right. Its area is $3/2$ times the
original area.}
\label{fig:section-volume}
\end{figure}

We call the change
\begin{equation}\label{eq:refinement-gain}
 g=\log\frac{Z_{\rm after}}{Z_{\rm before}}=\log f_x(c)
\end{equation}
the refinement's \emph{volume gain}. Lemma~\ref{lem:local-routines}
guarantees that a refinement requested by
\texttt{Select} gains more than $k$ in $\log Z$, whereas an answer
loses at most $-\log(1/2-1/(100k))=1+O(1/k)$.
Thus an inconclusive call to \texttt{Select} actually restores volume as it moves
an item. Since $Z\le1$, these increases must be offset by losses from
answers and repairs.
\label{sec:refinement-volume}

\subsubsection{Keeping the in-node DAGs small}\label{sec:repairs}

To keep the DAGs within the bounds of Lemma~\ref{lem:local-routines},
Algorithm~\ref{alg:repair} maintains degree below $k$ and directed paths
with fewer than
\begin{equation}\label{eq:path-threshold}
H=2^k
\end{equation}
vertices between comparisons. After one arc is inserted, the degree is
at most $k$ and every directed path has fewer than $2H=2^{k+1}$ vertices.
Further insertions could exceed these bounds, so \texttt{Repair} restores
the stricter bounds before the next comparison.

A repair selects items to move into children so that the parent's DAG
again satisfies the degree and path-length bounds. Its routine
\texttt{ChooseAnchor}$(D,x)$ chooses an interior position for the
specified item $x$. Lemma~\ref{lem:anchor-selection} gives the guarantee
needed for these choices.

\begin{algorithm}[H]
\caption{\texttt{Repair}$(v)$: restore the graph bounds after an answer.}
\label{alg:repair}
\DontPrintSemicolon
\KwIn{The node $v$ at which the answer was determined.}
\If{the graph at $v$ has a directed path on $H$ vertices}{
  $L\gets$ the lexicographically first $H$-vertex path, in path order\;
  \ForEach{$x\in L$ in path order}{
    $c\gets$ \texttt{ChooseAnchor}$(D_v,x)$\;
    \texttt{RefineAt}$(x,c)$\;
  }
}
\ElseIf{a vertex at $v$ has degree $k$}{
  $x\gets$ the smallest label of degree $k$\;
  $c\gets$ \texttt{ChooseAnchor}$(D_v,x)$\;
  \texttt{RefineAt}$(x,c)$\;
}
\end{algorithm}

One repair suffices: every new path on $H$ vertices contains the inserted
arc, and only its endpoints can newly reach degree $k$. Either repair
removes an endpoint of that arc, leaving a subgraph of the graph before
the answer.

\begin{lemma}[Anchor selection]\label{lem:anchor-selection}
Under the assumptions on $D$ in Lemma~\ref{lem:local-routines},
for any vertex $x$, \textnormal{\texttt{ChooseAnchor}}$(D,x)$ returns a dyadic
$c\in(\ell_x,r_x)$. The routine is deterministic and uses only a
neighborhood of $x$ whose radius depends on $k$.

Every position $c$ returned by \textnormal{\texttt{Select}} or
\textnormal{\texttt{ChooseAnchor}}, written in reduced form as
$c=(2i+1)/2^{m+1}$ with $m\ge0$, satisfies
\begin{equation}\label{eq:tariff}
\log f_x(c)\ge(1-1/k)m-4.
\end{equation}
\end{lemma}
\begin{proof}
See Appendices~\ref{sec:oracle} and~\ref{app:execution}.
\end{proof}

Since $m\ge0$, each repair move loses at most four in $\log Z$.
For a path repair, the dependence on $m$ yields a stronger lower bound
on the total change in $\log Z$. Section~\ref{sec:rare-refinements} uses
this bound to limit the number of refinements.

\subsection{From local choices to the comparison bound}\label{sec:operation-properties}

Lemmas~\ref{lem:local-routines} and~\ref{lem:anchor-selection}
supply answers and anchors for individual order-restriction DAGs. We also need these choices to preserve consistency
with all earlier answers when items move between nodes. Write
$Q(n)=n\ceil{\log n}$ for the cutoff on the transcript length
$|\mathcal T|$ in Algorithm~\ref{alg:compare}.

\begin{proposition}[Consistency and termination]\label{prop:legality}
During the first $Q(n)$ comparisons, the state has positive feasible volume,
and every represented order satisfies the transcript. Each call
terminates with at most $n+2$ refinements. The strict degree and path
bounds hold between calls.
\end{proposition}
\begin{proof}
See Appendix~\ref{app:execution}.
\end{proof}

To see Proposition~\ref{prop:legality}'s $n+2$ bound, consider one call to \texttt{Compare}.
Before it answers its query, only the two queried items can move. Once moved, an
item is isolated with interval $(0,1)$, so its density is one.
\texttt{Select} requires density greater than $2^k$ to move it again
(Lemma~\ref{lem:local-routines}), which prevents another move before the
answer. \texttt{Repair} then moves at most
$n$ items.

We next sketch why refinements are rare over a sequence of comparisons,
by tracking increases and decreases in $\log Z$.
By Lemmas~\ref{lem:local-routines} and~\ref{lem:section-volume}, each
answer loses at most $1+O(1/k)$ in $\log Z$, while a move requested by
\texttt{Select} gains more than $k$. The anchor bound~\eqref{eq:tariff}
limits each degree repair's loss to four. A path repair performs
$H=2^k$ refinements at once, but their anchors must be distinct.
The same anchor bound therefore makes the whole repair profitable,
with a total increase of at least $kH/4$ in $\log Z$, as
Section~\ref{sec:rare-refinements} proves.

Degree repairs occur at most
once per $k$ comparisons on average, since each removes $k$ comparison
arcs and each comparison inserts at most one. Because $\log Z$ starts at
zero and never exceeds zero, the gains
from the other moves require enough comparisons to offset them.
We thus obtain the following lemma.

\begin{lemma}[Refinement count]\label{lem:rare-refinements}
After $q\le Q(n)$ completed comparison calls, the total number $P$ of refinements
is at most $Cq/k$ for an absolute constant $C$.
\end{lemma}
\begin{proof}
See Section~\ref{sec:rare-refinements}.
\end{proof}

Finally, the refinement count and the anchor bound allow us to count
the total orders consistent with the transcript. Let $T_q$ be their
number after $q$ answers.

\begin{theorem}[Orders remaining after comparisons]\label{thm:fixed-stage}
For every integer $k\ge64$, the adversary with parameter $k$ is
deterministic and legal. There is a nonnegative
$\delta_k=O(\log k/k)$, independent of $n$ and the query sequence,
such that after any $q$ answers
\begin{equation}\label{eq:prefix-orders}
\log T_q\ge\log(n!)-(1+\delta_k)q.
\end{equation}
\end{theorem}
\begin{proof}
See Section~\ref{sec:potential}.
\end{proof}

When a correct sorter stops, $T_q=1$, so the theorem forces at least
$\log(n!)/(1+\delta_k)$ comparisons. Section~\ref{sec:runtime} chooses
$k$ as a function of $n$ to obtain the optimal asymptotic bound in
polynomial time.

\section{Counting the orders that remain}\label{sec:potential}

We prove Theorem~\ref{thm:fixed-stage} in two steps. First, we compare
the increases in $\log Z$ from moves requested by \texttt{Select} and from
path repairs with the losses from answers and degree repairs. This proves
the refinement count in Lemma~\ref{lem:rare-refinements}. We then count
orders consistent with the transcript using the volumes and the anchors
in the stored tree.

\subsection{Refinements are rare}\label{sec:rare-refinements}\label{sec:guarantees}

Write $\eta=1/(100k)$ for the error in the retained fraction in
Lemma~\ref{lem:local-routines}. Recording an answer between two anchors
leaves $Z$ unchanged.
Every other answer retains at least $1/2-\eta$ of its node's volume, so
its loss in $\log Z$ is at most
\begin{equation}\label{eq:comparison-loss}
a_\eta=-\log(1/2-\eta)=1+O(1/k).
\end{equation}
Let $G$ be the sum of the refinement gains through $q$ completed calls
to \texttt{Compare}.
Since $Z$ starts at one and never exceeds one,
\begin{equation}\label{eq:total-refinement-gain}
G\le\log Z+a_\eta q\le a_\eta q.
\end{equation}

\begin{proof}[Proof of Lemma~\ref{lem:rare-refinements}]
Let $D$ count degree repairs. Each removes $k$ arcs, and each call
inserts at most one arc. Thus $D\le q/k$. By \eqref{eq:tariff}, each such
move gains at least $-4$. A refinement requested by \texttt{Select} has
$f_x(c)>2^k$ by Lemma~\ref{lem:local-routines}, so its gain
$\log f_x(c)$ is greater than $k$, by \eqref{eq:refinement-gain}.

In a path repair, refining $x_i$ at $c_i$ changes the arc to $x_{i+1}$
into the bound $X_{x_{i+1}}>c_i$. The next anchor therefore satisfies
$c_{i+1}>c_i$. Thus these $H=2^k$ anchors are distinct. The anchors with
reduced denominator $2^{m+1}$ are $(2j+1)/2^{m+1}$ for $0\le j<2^m$.
Thus only $\sum_{m=0}^{k-2}2^m=2^{k-1}-1<H/2$ possible anchors have
$m<k-1$. At least $H/2$ of the selected anchors therefore have $m\ge k-1$.
By \eqref{eq:tariff}, every refinement contributes at least $-4$ to
$\log Z$, and each of these $H/2$ refinements contributes at least
$(1-1/k)(k-1)$ in addition. The total increase from the $H$ refinements
in this path repair is therefore at least
\[
\begin{aligned}
&\underbrace{(1-1/k)\frac H2(k-1)}_{
  \substack{\text{extra gain from }H/2\text{ anchors}\\
            \text{with }m\ge k-1}}
+\underbrace{(-4H)}_{
  \substack{-4\text{ from all }H\text{ anchors,}\\
            \text{including those with }m<k-1}}
\\[1ex]
&\qquad=H\left(\frac{k}{2}-5+\frac1{2k}\right)\ge\frac{kH}{4}.
\end{aligned}
\]
Every path repair in a completed call to \texttt{Compare} contributes
all $H$ refinements to $P$, the total number of refinements after $q$
completed calls. Path repairs contribute at least $k/4$ per refinement
on average. Refinements requested by \texttt{Select} gain more than $k$
(Lemma~\ref{lem:local-routines} and \eqref{eq:refinement-gain}), and
each of the $D$ degree repairs gains at least $-4$ by \eqref{eq:tariff}.
Summing these contributions and applying \eqref{eq:total-refinement-gain} gives
\[
\frac k4(P-D)-4D\le G\le a_\eta q,\qquad D\le q/k.
\]
Rearranging proves the claim, for example with
$C=8$ since $k\ge64$.
\end{proof}

The proof of Lemma~\ref{lem:rare-refinements} tells us that long paths
help pay for their own removal: their distinct anchors force
a large volume gain. Since $Z\le1$, these gains must be offset by losses
from comparisons and degree repairs. Both losses are bounded in terms
of the number of comparisons, so frequent simplification requires many
comparisons.

\subsection{Counting with the queried labels}\label{sec:movement-volume}

Recall that $T_q$ is the number of total orders consistent with the first
$q$ comparison answers. To lower-bound $T_q$, we consider all total orders
obtained by inserting the unqueried labels into orders of the queried labels
represented by the adversary's tree. This can include orders that the
tree itself excludes. For example, if $a<b$ lie in the same child subtree
and an unqueried label $z$ is stored at the root, the tree keeps $z$
outside that child block, while the transcript also permits $a<z<b$.

Let $s$ be the number of labels that have appeared in queries.
For the counting argument, we can omit the other labels without changing
the product volume $Z$. To see this, consider an unqueried item. Its
vertex has no incident arcs, since every arc records a comparison.
\texttt{Select} requests moves only for items in the current query.
\texttt{Repair} selects only vertices incident to arcs. Thus the item
stays at the root. Its interval remains $(0,1)$: no comparison involves
it, and no bound can propagate to it along an arc. Its coordinate
therefore contributes an independent factor of volume one. Omitting all
such coordinates leaves the volume $Z$ for the $s$ queried labels.

To count orders of these $s$ labels, we sample positions in the
adversary's tree. Assign each child at the reduced dyadic anchor
$c=(2i+1)/2^{m+1}$ the weight
\begin{equation}\label{eq:child-weight}
w(c)=\frac1{k^2}\left(\frac{1-1/k}{2}\right)^m.
\end{equation}
The sum over all possible anchors is $1/k$ because there are $2^m$
anchors for each $m$.

For each of the $s$ labels independently, start at the root. At each
node, enter a child with probability equal to its weight, or stop with
the remaining probability and draw a uniform coordinate in $(0,1)$
there. The stopping probability is at least $1-1/k$. Order the resulting
positions by the tree and its anchors.

For each label $x$, let $d_x$ be the depth of the
node storing it, and write $c_{x,1},\ldots,c_{x,d_x}$ for the child
anchors on the path from the root to that node.
The product of these weights over all labels is
\begin{equation}\label{eq:path-weight-product}
\mathcal W=\prod_x\prod_{j=1}^{d_x}w(c_{x,j}).
\end{equation}
A label stored at the root contributes one, so $\mathcal W$ is unchanged
if the product is taken over only the queried labels.

\begin{lemma}[Orders consistent with the transcript]\label{lem:packing}
After any of the first $Q(n)$ calls to \textnormal{\texttt{Compare}},
\[
T_q\ge n!(1-1/k)^s Z\mathcal W.
\]
The same inequality holds before the first call.
\end{lemma}
\begin{proof}
The rule above samples each queried label's position by following
children with probabilities $w(c)$ and choosing a uniform coordinate
at the node where it stops. These positions are independent and
identically distributed. Ties have probability zero, so each of their
$s!$ relative orders has probability $1/s!$.

The product $\mathcal W$ is the probability that all $s$ labels reach
the nodes where the adversary stores them. Once there, they all stop
with probability at least $(1-1/k)^s$. Conditional on these choices,
the independently uniform coordinates satisfy all node constraints with
probability equal to the product of the node volumes. Omitting unqueried
labels leaves that product equal to $Z$.

Multiplying these three factors gives probability at least
$(1-1/k)^s Z\mathcal W$ of obtaining an order consistent with the
transcript, by Proposition~\ref{prop:legality}. Since each relative order
has probability $1/s!$, there are at least $s!(1-1/k)^s Z\mathcal W$
such orders of the queried labels.

Each extends to $\binom ns(n-s)!=n!/s!$ full orders: choose the positions
of the queried labels and arrange the remaining labels. Every extension
respects the transcript, since no answer involves an unqueried label.
Therefore
\[
T_q\ge \bigl[s!(1-1/k)^s Z\mathcal W\bigr]\frac{n!}{s!}
    =n!(1-1/k)^s Z\mathcal W.
\]
\end{proof}

\subsection{Bounding the number of remaining orders}\label{sec:comparison-cost}

Each refinement multiplies the product volume $Z$ by $f_x(c)$ and the
sampling weight $\mathcal W$ by $w(c)$. The anchor guarantee relates
these two changes: the volume gain almost pays for the loss in sampling
weight. This is the cancellation behind Theorem~\ref{thm:fixed-stage}.

\begin{proof}[Proof of Theorem~\ref{thm:fixed-stage}]
For the first $Q(n)$ calls to \texttt{Compare}, legality and termination
follow from Proposition~\ref{prop:legality}. Later calls use fixed ranks
consistent with the recorded answers. All choices are deterministic.
We first prove the bound for $q<Q(n)$.

Let $s$ be the number of queried labels and put
$d_k=-\log(1-1/k)=O(1/k)$. Taking logarithms in
Lemma~\ref{lem:packing} gives
\[
\log T_q\ge\log(n!)-s d_k+\log Z+\log\mathcal W.
\]
Since $s\le2q$, the term $s d_k$ costs only $O(q/k)$.
It remains to control the loss $-\log\mathcal W$.

A refinement through anchor $c$ contributes $\ell(c)=-\log w(c)$ to
this loss. For $c=(2i+1)/2^{m+1}$ in reduced form,
\eqref{eq:child-weight} gives
\[
\ell(c)=2\log k+(1+d_k)m.
\]
\begin{samepage}
If $g=\log f_x(c)$ is the refinement's volume gain, the anchor
guarantee~\eqref{eq:tariff} implies $m\le(g+4)/(1-1/k)$. Hence
\[
\ell(c)\le 2\log k+\frac{1+d_k}{1-1/k}(g+4)=ag+b,
\]
where $a=(1+d_k)/(1-1/k)$ and $b=4a+2\log k$.
Thus $a\ge1$, $a=1+O(1/k)$, and $b=O(\log k)$.

\end{samepage}

Let $P$ be the number of refinements and $G$ their total volume gain.
Summing over their anchors $c_r$ gives
\[
-\log\mathcal W=\sum_r\ell(c_r)\le aG+bP.
\]
The volume accounting bound~\eqref{eq:total-refinement-gain} gives
$G\le\log Z+a_\eta q$. Substituting both inequalities into the counting
bound yields
\begin{align*}
\log T_q
&\ge \log(n!)-s d_k+\log Z-aG-bP\\
&\ge \log(n!)-s d_k+(1-a)\log Z-aa_\eta q-bP.
\end{align*}
The volume terms have combined into $(1-a)\log Z$, which is nonnegative
because $a\ge1$ and $Z\le1$. Discarding this term, using $s\le2q$, and
applying $P\le Cq/k$ from Lemma~\ref{lem:rare-refinements}, we obtain
\[
\log T_q\ge\log(n!)-\left(aa_\eta+2d_k+\frac{Cb}{k}\right)q.
\]
Since $a_\eta=1+O(1/k)$ by \eqref{eq:comparison-loss}, we may take
\[
\delta_k=aa_\eta-1+2d_k+\frac{Cb}{k}
        =O\!\left(\frac{\log k}{k}\right).
\]
This proves \eqref{eq:prefix-orders} for $q<Q(n)$.
For $q\ge Q(n)\ge\log(n!)$, its right-hand side is nonpositive and
$T_q\ge1$, so the bound holds for all $q$.
\end{proof}

Intuitively, the proof of Theorem~\ref{thm:fixed-stage} shows that the
volume gains almost pay for the losses in sampling weight. The remaining
$O(\log k)$ cost per refinement totals only $O(q\log k/k)$, because
Lemma~\ref{lem:rare-refinements} limits the number of refinements to
$O(q/k)$. This gives the error term $\delta_k=O(\log k/k)$ in the
theorem's bound on the number of remaining orders.

The bound on $T_q$ also applies to tasks where the algorithm may stop
with several total orders still possible (Section~\ref{sec:consequences}).

\section{Running time}\label{sec:runtime}\label{sec:parameter-selection}

\texttt{Select} and \texttt{ChooseAnchor} inspect neighborhoods in an
order-restriction DAG whose sizes depend only on $k$. Their cost also
depends on the precision of the interval endpoints. The following lemma
bounds the number of digit assignments they enumerate and the precision
of the anchors they return.

\begin{lemma}[Cost of \texttt{Select} and \texttt{ChooseAnchor}]\label{lem:local-cost}
For \textnormal{\texttt{Select}} and \textnormal{\texttt{ChooseAnchor}}
under the assumptions of Lemmas~\ref{lem:local-routines}
and~\ref{lem:anchor-selection}, there is a computable
budget $E_k$, depending only on $k$, such that each call enumerates at
most $E_k$ digit assignments. If the stored interval bounds have at most
$\Lambda$ fractional binary digits, every returned anchor has at most
$\Lambda+\log E_k$ such digits.
\end{lemma}
\begin{proof}
See Theorem~\ref{thm:local} and Appendix~\ref{app:arithmetic}.
\end{proof}

A fixed program generates the parameters and $E_k$ for
$k=64,128,\ldots$, writing each completed tuple in binary. On input
size $n$, run this program for $n$ steps and choose the largest completed
$k$ with $E_k\le n$, denoted by $k(n)$. If no such value exists, answer from the fixed label
order. The simulation writes at most $n$ bits, so parsing its output
and selecting a tuple also take polynomial time.

For every $k$ in this sequence, both its generation time and $E_k$ are finite.
That tuple therefore qualifies for all sufficiently large $n$, proving
$k(n)\to\infty$.\footnote{These parameters give an asymptotic guarantee,
with no claim of practical running time.} Appendix~\ref{app:arithmetic}
shows that the interval endpoints require polynomially many bits, and
that tree traversal and updates to the in-node DAGs take polynomial time.
Each comparison calls \texttt{Select} at most three times and
\texttt{ChooseAnchor} at most $n$ times, giving a fixed polynomial bound
on bit operations per query, independent of the length of the interaction.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The adversary is deterministic and polynomial-time. The fixed label
order gives legal answers, and legality for every parameter $k\ge64$
follows from Theorem~\ref{thm:fixed-stage}. For sufficiently large $n$,
the procedure above selects a value $k(n)$ with $E_{k(n)}\le n$.
A correct sorter can then stop only when $T_q=1$, which requires
\[
q\ge\frac{\log(n!)}{1+\delta_{k(n)}}=(1-o(1))n\log n,
\]
since $\delta_k=O(\log k/k)$ and $k(n)\to\infty$.
\end{proof}

\section{Consequences and further questions}\label{sec:consequences}

The bound on the number of total orders consistent with the answers
(Theorem~\ref{thm:fixed-stage}) also yields comparison lower bounds when
the algorithm starts or finishes with a partial order.
The two settings have different information bounds:
initial relations reduce what remains to be learned, whereas a target
partial order specifies what the algorithm must establish.

\subsection{Producing a prescribed partial order}

Let $R$ be a partial order on $n$ slots. In \emph{partial-order production},
the input consists of $n$ keys with no known relations. The algorithm must
assign one key to each slot so that the key in slot $u$ is smaller than
the key in slot $v$ whenever $u<_R v$. Sorting corresponds to a chain.
Finding the minimum corresponds to one slot preceding all the others,
with no other required relations.

A fixed assignment is valid for exactly $e(R)$ total orders of the keys.
The information-theoretic lower bound is therefore
\[
I(R)=\log(n!)-\log e(R).
\]
Cardinal et al.~\cite{cardinal-production} give a deterministic
polynomial-time algorithm using $I(R)+o(I(R))+O(n)$ comparisons.

\begin{corollary}[Partial-order production]\label{cor:production}
The adversary of Theorem~\ref{thm:main} forces every
correct comparison algorithm producing an $n$-element partial order $R$
to make at least
\[
(1-o(1))I(R)
\]
comparisons. The $o(1)$ term depends only on $n$.
\end{corollary}
\begin{proof}
See Appendix~\ref{app:consequences}.
\end{proof}

Its leading term matches Cardinal et al.'s upper bound when
$I(R)=\omega(n)$. The information bound can be smaller than the task's
comparison complexity. For example, producing a minimum has
$I(R)=\log n$ and requires $n-1$ comparisons.

\subsection{Sorting from supplied partial information}

Now let $P$ describe relations already known between the input keys,
supplied as a DAG. The sorter must identify one of its $e(P)$ linear
extensions, so the information bound is $\log e(P)$.

\begin{corollary}[Supplied partial information]\label{cor:initial-poset}
There is a deterministic adversary that can be initialized from any
$n$-element partial order $P$ in polynomial time, gives legal answers in
polynomial time per comparison, and forces every correct sorter to make
at least
\[
(1-o(1))\log e(P)-O(n\log\log n)
\]
additional comparisons. Both error terms are uniform over $P$.
\end{corollary}
\begin{proof}
See Appendix~\ref{app:consequences}.
\end{proof}

The construction uses Cardinal et al.'s polynomial-time procedure~\cite{cardinal-production} to
extend $P$ to a \emph{weak order}: a sequence of antichain layers, with
every key in an earlier layer preceding every key in a later one.
The additional relations reduce $\log e(P)$ by at most
$O(n\log\log n)$.
Run an independent copy of our adversary within each layer and answer
between layers from their fixed order. All copies use the same parameters,
chosen from the total size $n$, so the guarantee also covers small layers.

The comparison bound approaches $\log e(P)$ when
$\log e(P)=\omega(n\log\log n)$. Kahn and Kim's adversary already forces
$\Omega(\log e(P))$ for every $P$. The improvement here is the
coefficient approaching one in this regime.

\subsection{Sampling linear extensions}

Huber~\cite{huber-sampling} gives a near-linear expected-time exact
sampler for height-two posets of bounded degree. Our contraction
estimate also gives a sampler for any fixed degree and directed-height
bounds.

\begin{corollary}[Exact sampling]\label{cor:exact-sampling}
Fix integers $d,h\ge1$. Given adjacency lists of an $n$-vertex DAG of
degree at most $d$ and with directed paths of at most $h$ vertices, one
can sample a linear extension exactly uniformly using
$O(n\log n)$ arithmetic operations and fair random bits in
expectation.
\end{corollary}
\begin{proof}
See Appendix~\ref{app:exact-sampling}.
\end{proof}

\subsection{Open questions}

Can a deterministic polynomial-time adversary force
$(1-o(1))\log e(P)$ further comparisons for every supplied partial order
$P$? The additive loss in Corollary~\ref{cor:initial-poset} can overwhelm
the information that remains. For two disjoint chains of length $n/2$,
$\log e(P)=\Theta(n)$. For a chain on $n-1$ items and one unrelated item,
$\log e(P)=\log n$.

Reducing the additive loss to $O(n)$ would already extend the useful
range. Cardinal et al.~\cite[Section~4]{cardinal-production} exhibit
partial orders $P$ for which every weak-order extension $W$ satisfies
$\log e(W)\le\log e(P)-\Omega(n\log\log n)$. A sharper construction must
therefore preserve more of the possible interleavings between layers.

Initial partial information also arises when sorting points whose
locations are known only to lie in specified intervals
\cite{imprecise-points,interval-orders}. Extending our adversary to those
models would require answers compatible with realizable coordinates and
with the permitted geometric operations.

\paragraph{Volume approximation for order-restriction DAGs.}
The closures of the regions $K(D)$ are \emph{marked order polytopes}
\cite{marked-order-polytopes}: fixed marked elements encode the interval
endpoints. This connects the local calculations of this paper to a
global approximation problem. For fixed integers $d,h$, can a
deterministic algorithm, given an order-restriction DAG of degree at most
$d$, directed paths of at most $h$ vertices, rational interval endpoints,
and $0<\varepsilon<1$, compute
\[
(1-\varepsilon)V(D)\le\widehat V\le(1+\varepsilon)V(D)
\]
in time polynomial in the input bit length and $1/\varepsilon$, with
the polynomial allowed to depend on $d,h$?
Assume $V(D)>0$. This asks for a deterministic fully polynomial-time
approximation scheme (FPTAS). Theorem~\ref{thm:local} supplies local
enclosing intervals, but its enumeration bound is not polynomial in the
inverse accuracy.

A concrete first case is $h=2$, $d=3$, with every interval equal to
$(0,1)$. Orient the edges of a bipartite graph from one side to the other.
Reflecting the coordinates on the second side changes $X_a<X_b$ into
$Y_a+Y_b<1$, preserving volume. Thus this case is also a volume problem
for bipartite independent-set polytopes. Recent deterministic schemes
give approximation guarantees for suitable truncations of these polytopes
\cite{bencs-regts-volume}. Whether corresponding guarantees hold for the
full interval $(0,1)$ is the question posed here.

\paragraph{The remaining gap to deterministic counting.}
When every interval is $(0,1)$, $V(D)=e(P)/n!$ for the partial order $P$
represented by $D$~\cite{stanley}. For general $P$, a deterministic
approximation scheme for $e(P)$ remains open
\cite[Sections~3.6 and~12.2]{chan-pak-survey}. Even a deterministic
constant-factor approximation would imply an FPTAS. Apply it to the
disjoint union of copies of the partial order $P$, divide by the number
of ways to interleave the copies, and take a root. The corresponding DAG
is a disjoint union of copies of $D$, so the degree and path-length bounds
are preserved. Thus the same argument applies for each fixed $d,h$
(Appendix~\ref{app:counting-amplification}).
An FPTAS for arbitrary $P$ would also resolve the supplied-partial-order
question above: estimate both comparison branches and retain the one
with the larger estimate (Appendix~\ref{app:counting-adversary}).
Our adversary does not supply such a counting algorithm: it uses local
probability information and makes additional restrictions whose total
cost is controlled by the analysis. Can these local calculations be
made sufficiently efficient at high accuracy to estimate global volume?

\clearpage
\pagestyle{appendixpages}
\begin{center}
\setlength{\fboxsep}{12pt}
\setlength{\fboxrule}{1pt}
\fcolorbox{red!65!black}{red!4}{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\raggedright
{\Large\bfseries\color{red!65!black}You are now entering AI-slop-land.\par}
\medskip
\large
The appendices of this paper have not been carefully reviewed by a human.
The main sorting result has been formalized in
\href{https://github.com/nicknash/sorting-adversary-proofs}{Lean}.
\end{minipage}}
\end{center}
\bigskip
\appendix
\section{Canonical intervals and densities}\label{app:geometry}

We prove Lemma~\ref{lem:interior} for order-restriction DAGs. We then establish the
density bounds used to choose anchors and analyse probability certificates.

\subsection{Normalization and restriction}

\begin{lemma}[Normalization]\label{lem:normalization}
\textnormal{\texttt{Normalize}} preserves $K(D)$. The resulting region
has positive volume if and only if every interval has positive width;
in that case the intervals are canonical.
\end{lemma}
\begin{proof}[Proof of Lemmas~\ref{lem:normalization} and~\ref{lem:interior}]
Every propagated bound is already implied by an arc and an interval
bound. A forward topological pass propagates every lower bound to all
its successors; the reverse pass propagates every upper bound to all
its predecessors. Thus normalization preserves the region and gives
$\ell_x\le\ell_y$ and $r_x\le r_y$ along every arc $x\to y$.

Positive volume requires positive widths. Conversely, suppose all widths
are positive. Choose numbers $0<\theta_x<1$ increasing in a topological
order, and set
\[
X_x=(1-\theta_x)\ell_x+\theta_xr_x.
\]
Along an arc $x\to y$, increasing $\theta_x$ to $\theta_y$ strictly
increases this value, because $r_x>\ell_x$. Replacing the endpoints by
$\ell_y,r_y$ cannot decrease it. Thus $X_x<X_y$, all interval bounds
hold strictly, and a small open neighborhood is feasible.

Now fix $X_x=c$ in the normalized interval and delete its coordinate.
Every incident inequality becomes exactly the bound imposed by
\texttt{Restrict}, while all other inequalities persist. This proves
that the resulting region is the section at $c$. Lower bounds propagate forward
and upper bounds backward. Any earlier lower bound that reached a
successor through $x$ is superseded by $c>\ell_x$; any earlier upper
bound that reached a predecessor through $x$ is superseded by $c<r_x$.
The normalized intervals of the remaining coordinates are therefore
\begin{equation}\label{eq:section-intervals}
\begin{cases}
(\ell_y,\min(r_y,c)),&y\text{ precedes }x,\\
(\max(\ell_y,c),r_y),&y\text{ succeeds }x,\\
(\ell_y,r_y),&y\text{ is incomparable with }x.
\end{cases}
\end{equation}
A predecessor retains positive width because $r_y>\ell_y$ and
$c>\ell_x\ge\ell_y$. A successor does too because $r_y>\ell_y$ and
$c<r_x\le r_y$. Other widths are unchanged. The criterion just proved
shows that the section has positive volume. Since this holds for every
$c\in(\ell_x,r_x)$, that interval is exactly the coordinate projection. The volume identity
in Lemma~\ref{lem:interior} follows from the definition of $f_x(c)$ as
section volume divided by $V(D)$.
\end{proof}

\subsection{Bounds from convex sections}

Let $V$ be the set of coordinates,
let $N=|V|$, and let
$K\subseteq\R^V$ be their feasible region.
For a coordinate $x$ and a real number $t$, write
\[
K_x(t)=\{(z_i)_{i\ne x}:z\in K,\ z_x=t\},
\qquad S_x(t)=\vol_{N-1}K_x(t).
\]
Here $K_x(t)$ is the $(N-1)$-dimensional section obtained by fixing
coordinate $x$ at $t$. The uniform distribution on $K$
therefore gives $x$ the density
\[
f_x(t)=\frac{S_x(t)}{\vol_N K}.
\]
These formulas define $f_x$ pointwise, and we use this definition throughout.
If some coordinates have already been fixed, we use the same
definitions in the remaining free coordinates. In dimension zero, the
volume of the singleton consisting of the empty assignment is one.

\begin{lemma}[Density of a linear projection]\label{lem:projection-density}
Let $C\subseteq\R^d$ be a bounded open convex region of positive volume,
and let $\varphi$ be a nonzero linear functional with
$\varphi(C)=(\ell,r)$ of width $W$. For $X$ uniform on $C$, the density
$g$ of $\varphi(X)$ satisfies
\[
g(t)\le\frac dW,\qquad
g(t)\ge\frac{4^{-(d-1)}}W
\quad(\ell+W/4\le t\le r-W/4).
\]
\end{lemma}
\begin{proof}
An invertible linear change of coordinates makes $\varphi$ the first
coordinate. Its constant Jacobian preserves uniformity on the transformed
region, so it suffices to prove the bounds for a coordinate projection.
Write $S(t)$ for the section volume at that coordinate's value $t$;
then $g(t)=S(t)/\vol C$.

Choose points in $\overline C$ whose first coordinates are $\ell$ and $r$.
Such points exist because $C$ is bounded. For $\ell<t<s<r$, join every
point of the section at $t$ to the point at $r$. Since $C$ is open and
convex, the image with first coordinate $s$ lies in the section of $C$ there. Each of its
$d-1$ directions is scaled by $(r-s)/(r-t)$, so
\begin{equation}\label{eq:push-upper}
S(s)\ge\left(\frac{r-s}{r-t}\right)^{d-1}S(t)
\qquad(t<s).
\end{equation}
Joining instead to the point at $\ell$ gives
\begin{equation}\label{eq:push-lower}
S(s)\ge\left(\frac{s-\ell}{t-\ell}\right)^{d-1}S(t)
\qquad(s<t).
\end{equation}
Normalize these inequalities and integrate over $s$ on both sides of $t$:
\[
1\ge g(t)\left(
\int_\ell^t\left(\frac{s-\ell}{t-\ell}\right)^{d-1}ds+
\int_t^r\left(\frac{r-s}{r-t}\right)^{d-1}ds\right)
=\frac{Wg(t)}{d}.
\]
Thus $g(t)\le d/W$.

For the lower bound, choose $t_0$ with $g(t_0)\ge1/W$, which exists
because $g$ integrates to one over an interval of length $W$. For any
$s\in[\ell+W/4,r-W/4]$, the appropriate ratio in
\eqref{eq:push-upper} or \eqref{eq:push-lower} is at least $1/4$.
Consequently
\[
g(s)\ge4^{-(d-1)}g(t_0)\ge\frac{4^{-(d-1)}}{W}.
\]
The case $s=t_0$ satisfies the same bound directly.
\end{proof}

\begin{lemma}[Coordinate density bounds]\label{lem:fiber}
Let $D$ be a canonical order-restriction DAG with $V(D)>0$, and suppose
$x$ has at most
$B$ other comparable coordinates and canonical interval $(\ell,r)$ of
width $W$. Its density satisfies
\begin{align}
f_x(t)&\le\frac{B+1}{W},\label{eq:fiber-upper}\\
f_x(t)&\ge\frac{4^{-B}}{W}
\qquad(\ell+W/4\le t\le r-W/4).\label{eq:fiber-lower}
\end{align}
\end{lemma}
\begin{proof}
Fix all coordinates incomparable with $x$, at values leaving a nonempty
region. By the section formula in Lemma~\ref{lem:interior}, each such
fixing leaves $x$'s canonical interval unchanged. The remaining region
$C$ is open and convex, has dimension $d\le B+1$, and still projects
onto $(\ell,r)$ in coordinate $x$. Lemma~\ref{lem:projection-density}
therefore gives both required bounds for the density of $x$ in $C$.

Average over the fixed coordinates. If $\omega$ denotes their values,
$C_\omega$ the remaining region, and $g_\omega$ its coordinate density,
integration of each section gives the pointwise identity
\[
f_x(t)=
\frac{\int \vol(C_\omega)g_\omega(t)\,d\omega}
     {\int \vol(C_\omega)\,d\omega}.
\]
Empty slices contribute zero. The bounds on $g_\omega$ are uniform in
$\omega$, so they also hold for $f_x$.
\end{proof}

\begin{lemma}[A bound for small differences]\label{lem:gap}
Let $X$ be uniform on $K(D)$ for a canonical order-restriction DAG
$D$ with $V(D)>0$, and suppose $x$ has
at most $B$ other comparable coordinates and canonical interval of width
$W$. Let $Y$ be a fixed number or $X_y$ for any distinct free coordinate
$y$. For every interval $I$ of length $a$,
\begin{equation}\label{eq:gap}
\Prb(X_x-Y\in I)\le\frac{(B+1)a}{W}.
\end{equation}
\end{lemma}
\begin{proof}
For a fixed number $Y$, integrate the coordinate-density upper bound
over $I+Y$. Now let $Y=X_y$ for any free coordinate $y\ne x$.
As above, fix all coordinates incomparable with $x$. The remaining
convex region $C$ has dimension $d\le B+1$, and $x$ retains its
width $W$. We show that the projection $X_x-X_y$ has width
at least $W$ in each such region.

If $y$ is incomparable with $x$, it is now fixed, so the projection is
a translate of $X_x$ and has width $W$. Otherwise $y$ remains free.
Write $(\ell_z,r_z)$ for canonical intervals in $C$; $x$'s endpoints
are unchanged. If a directed path goes from $x$ to $y$, then $r_y\ge r_x$.
Fixing $X_y=t\in(\ell_y,r_y)$ leaves $x$ the interval
$(\ell_x,\min(r_x,t))$, by Lemma~\ref{lem:interior}. As $t$ approaches
$r_y$, its width tends to $W$. On that section the difference
$X_x-t$ varies over an interval of the same width. Thus the projection
of the whole region $C$ has width at least $W$.
If a directed path goes from $y$ to $x$, let $t$ approach $\ell_y$ instead.
Here $\ell_y\le\ell_x$, and the remaining interval
$(\max(\ell_x,t),r_x)$ again has width tending to $W$.

Lemma~\ref{lem:projection-density} bounds the conditional density of the
difference by $d/W\le(B+1)/W$. Integrating over $I$ and averaging over
the fixed coordinates proves \eqref{eq:gap}. If both coordinates have
at most $B$ comparable coordinates, exchanging $x$ and $y$ gives the
same bound with $\max(W_x,W_y)$ in the denominator.
\end{proof}

\subsection{Density in a central interval}

A density is \emph{log-concave} if its positive support is convex and its
logarithm is concave there. The coordinate densities above are log-concave pointwise: the uniform
density on $K$ is log-concave, and integrating out the other coordinates
preserves this property by Pr\'ekopa's marginal theorem
\cite[Theorem~8]{prekopa}. We finish with the density bound used for
positions having substantial probability on each side.

\begin{lemma}[Density at central positions]\label{lem:central-quantiles}
Let $X$ have a log-concave density $f$. If
$\Prb(X\le c)\ge p$ and $\Prb(X\ge c)\ge p$ for some $0<p\le1/2$, then
\[
f(c)\ge p\sup_t f(t).
\]
\end{lemma}
\begin{proof}
For $s\le c\le t$, log-concavity gives
\[
f(s)f(t)\le f(c)f(s+t-c).
\]
Indeed, $c$ and $s+t-c$ are complementary convex combinations of $s,t$;
multiply the two log-concavity inequalities. Fixing $t\ge c$ and
integrating over $s\le c$ gives
\[
p f(t)\le f(c)\int_{-\infty}^c f(s+t-c)\,ds\le f(c).
\]
Here the first inequality uses the mass at least $p$ to the left of $c$,
and the last uses that a density integrates to one. Fixing $s\le c$ and
integrating over $t\ge c$ instead uses the right-hand mass and gives
$p f(s)\le f(c)$. Taking the supremum over both sides of $c$ proves the
claim.
\end{proof}

\begin{lemma}[Density in a central interval]\label{lem:central-density}
Let $X$ be uniform on $K(D)$ for an order-restriction DAG $D$ with
$V(D)>0$. Suppose
$J=[u,v]\subset(\ell_x,r_x)$ satisfies
\[
\Prb(X_x\le u)\ge\tfrac14,\qquad
\Prb(X_x\in J)\ge\tfrac14,\qquad
\Prb(X_x\ge v)\ge\tfrac14.
\]
Then, for every $c\in J$,
\[
f_x(c)\ge\frac1{16|J|}.
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:central-density}]
Put $M=\sup_t f_x(t)$. The inside-mass condition gives $M|J|\ge1/4$.
Every $c\in J$ has probability at least $1/4$ on each side, so
Lemma~\ref{lem:central-quantiles} gives $f_x(c)\ge M/4\ge1/(16|J|)$.
\end{proof}

\section{Local calculations on order-restriction DAGs}\label{sec:oracle}

We construct the routines in Lemmas~\ref{lem:local-routines}
and~\ref{lem:anchor-selection} for a single order-restriction DAG. Both use lists of intervals enclosing the
queried coordinates. A pair of disjoint intervals certifies an order, and a list
of intervals can certify how much probability lies on each side of a
candidate anchor interval.

\subsection{A coordinate update with finitely many choices}

Let $D$ be an order-restriction DAG with canonical interval endpoints
$\ell_z,r_z$. Write $G$ for its underlying graph. For a current assignment $Y$, the interval permitted at coordinate $z$ has endpoints
\[
L_z=\max\bigl(\{\ell_z\}\cup\{Y_u:u\to z\}\bigr),\qquad
U_z=\min\bigl(\{r_z\}\cup\{Y_u:z\to u\}\bigr).
\]
Fix a power of two $S$. For a digit $j\in\{0,\ldots,S-1\}$, update
\begin{equation}\label{eq:digit-update}
Y_z\gets\frac{Y_z+(S-1-j)L_z+jU_z}{S}.
\end{equation}
The coefficients are nonnegative and sum to one. Thus an assignment
satisfying the interval bounds and arc inequalities weakly continues to
do so after an update, including when $L_z=U_z$.

Choosing the digit uniformly preserves the uniform distribution on the
feasible region. Start from a uniform feasible assignment and condition
on all coordinates other than $z$. Then $Y_z$ is uniform
on $(L_z,U_z)$. Its normalized position
$r=(Y_z-L_z)/(U_z-L_z)$ is sent to
\[
r'=\frac{r+j}{S}.
\]
For a fixed digit, this is uniform on the corresponding one of the $S$
equal subintervals. Averaging over the digits makes $r'$ uniform on
$(0,1)$ again.

\subsection{The enclosing-interval guarantee}

In Algorithm~\ref{alg:finite-digits}, call the vertices at distance
$\rho$ from $T$ the \emph{boundary}, and those at smaller distance the
\emph{interior}. A \emph{sweep} is one repetition of the updates over
the interior vertices. If there are $b'$ interior vertices, the list has
\begin{equation}\label{eq:digit-count}
N=S^{b't}
\end{equation}
entries, counting repetitions. Each interior vertex has all its neighbors
in the retained DAG.

\begin{theorem}[Local enclosing intervals]\label{thm:local}
Let $d,h\ge1$ be integers and let $\delta,\alpha\in(0,1)$ be rational.
There are computable parameters $S,t,\rho$ and a bound $E$, depending
only on $d,h,\delta,\alpha$, with the following property.

Suppose $D$ is an order-restriction DAG with canonical dyadic intervals,
degree at most $d$, directed paths of at most $h$ vertices, and
$V(D)>0$. Write $K=K(D)$. For any nonempty set $T$ of
one or two coordinates, Algorithm~\ref{alg:finite-digits} returns a list
satisfying two guarantees:
\begin{enumerate}
\item A uniformly selected entry and a uniform feasible assignment $X$ can
be drawn jointly so that $A_x\le X_x\le B_x$ for every $x\in T$.
\item At most a fraction $\alpha$ of its entries have
$\max_{x\in T}(B_x-A_x)>\delta$.
\end{enumerate}
The calculation enumerates at most $E$ digit assignments. If the stored
bounds have at most $\Lambda$ fractional binary digits, every computed
endpoint has at most $\Lambda+\log E$ fractional digits.
\end{theorem}
\begin{proof}
The enclosure and dependence arguments follow below. See
Appendix~\ref{app:coupling} for the width and enumeration bounds, and
Appendix~\ref{app:arithmetic} for the precision bound.
\end{proof}

The enclosure guarantee holds for every finite number of sweeps and
every choice of radius $\rho\ge1$. Start a full assignment uniformly on
$K$ and update the entire graph with independent uniform digits. Share
its digits with the two endpoint calculations at interior vertices.
The update is increasing in every coordinate, since maxima, minima, and
the nonnegative linear combination in \eqref{eq:digit-update} are
increasing. Thus it preserves the inequalities $A_z\le X_z\le B_z$ at
an interior update. At a boundary vertex the full position always remains
between its fixed interval endpoints, even as it changes during the full
calculation. The full assignment remains uniform, and every interior
digit sequence has probability $1/N$. This proves the first guarantee.

\subsection{How far a sweep can reach}\label{sec:finite-dependence}

For the width estimate, consider lower and upper sweeps that update the
full graph. In either calculation, the update of a coordinate uses the
new values of its predecessors, the old values of its successors, and
its own old value. The resulting values are independent of the choice
of topological order because these dependencies specify every update.

To trace a dependency backwards through one sweep, follow new values
along incoming arcs. This follows a directed path with at most $h-1$
arcs. Moving from that path to an old value crosses at most one more
arc. A value after $t$ sweeps thus depends only on digits, bounds and
initial values within distance $ht$. With $\rho=ht+1$, every update
in this dependency calculation is in the retained interior. Its initial
values, stored bounds, and digits are the same in the local and full
calculations. Consequently the queried endpoints agree exactly for
every assignment of the digits, with arbitrary digits outside the
retained region.

Appendix~\ref{app:coupling} bounds the widths on the full graph.
Exact agreement transfers that estimate to the local lists.

\subsection{From intervals to answers and anchors}

The enclosure guarantee makes the fractions counted by \texttt{Select}
lower bounds on the corresponding answer probabilities.

The routine \texttt{ChooseAnchor} uses a one-coordinate list. It tests
whether a proposed interval contains at least a quarter of the mass,
with at least a quarter on either side. The test counts entries lying
wholly in each of these three regions. On success it rounds within the
tested interval. On failure it rounds in the middle half of the
coordinate's range. Appendix~\ref{app:certificates} gives the endpoint
selection and shows that a failed test identifies a short coordinate
interval. The gain and precision estimates in
Appendix~\ref{app:execution} complete the proof of
Lemmas~\ref{lem:local-routines} and~\ref{lem:anchor-selection}.

\begin{algorithm}[H]
\caption{\texttt{ChooseAnchor}$(D,x)$: choose an interior position.}
\label{alg:choose-anchor}
\DontPrintSemicolon
\KwIn{A canonical order-restriction DAG $D$ and a coordinate $x$ with interval $(\ell_x,r_x)$.}
\KwOut{A dyadic position $c\in(\ell_x,r_x)$.}
$J\gets$ \texttt{CentralInterval}$(D,x)$\;
\If{$J$ is \textnormal{\texttt{FAIL}}}{
  $W_x\gets r_x-\ell_x$\;
  $J\gets[\ell_x+W_x/4,\ r_x-W_x/4]$\;
}
\Return \texttt{RoundUp}$(J)$\;
\end{algorithm}

\section{Why the enclosing intervals become narrow}\label{app:coupling}

We analyse lower and upper calculations on the full graph, with a
fresh independent uniform digit at every vertex in every sweep. By
Appendix~\ref{sec:finite-dependence}, the queried endpoints have the
same distribution as those in the finite local list.

\subsection{The decrease after one sweep}
Write $\Delta_z=B_z-A_z$. Superscripts old and new refer to the start
of a sweep and the value after a coordinate's update. For a
vertex $z$, the shared digit $j_z$ gives
\begin{equation}\label{eq:local-coupling}
\Delta_z^{\rm new}\le
\frac1S\Delta_z^{\rm old}
+\frac{S-1-j_z}{S}\max_{u\to z}\Delta_u^{\rm new}
+\frac{j_z}{S}\max_{z\to u}\Delta_u^{\rm old},
\end{equation}
with an empty maximum equal to zero. The stored interval bounds in the two calculations are identical.

Let $B_h(z)$ be the vertices at undirected distance at most $h$ from $z$. Put
$D=\max_{u\in B_h(z)}\Delta_u^{\rm old}$ and
$a_u=(S-1-j_u)/S$. At $z$, \eqref{eq:local-coupling} gives
\[
\Delta_z^{\rm new}\le(1-a_z)D+
                           a_z\max_{u\to z}\Delta_u^{\rm new}.
\]
Follow a predecessor attaining the maximum, and continue backwards to a
source. This path has at most $h$ vertices; all its vertices and their
successors lie in $B_h(z)$. At the source the predecessor term is zero.
Substitution along the path bounds the new width by
$\bigl(1-\prod_u a_u\bigr)D$.

Write $\Delta_z(s)$ for the width after $s$ sweeps.
Call the pair $(z,s)$ \emph{bad} if, during sweep $s$, the digit at $z$
or any vertex preceding $z$ on a directed path equals $S-1$. Otherwise all factors $a_u$ in the
preceding expansion are at least $1/S$, and there are at most $h$ of
them. Put $\beta=1-S^{-h}$. Consequently,
\begin{equation}\label{eq:local-one-sweep}
\Delta_z(s)\le\kappa_z(s)\max_{u\in B_h(z)}\Delta_u(s-1),
\qquad
\kappa_z(s)=
\begin{cases}
1,&(z,s)\text{ is bad},\\
\beta,&\text{otherwise}.
\end{cases}
\end{equation}

\subsection{Choosing the parameters}

Write $r=2$ for the bound on the number of queried coordinates.
Both $B_h(z)$ and the set consisting of $z$ and its directed-path
predecessors have at most $M$ vertices. Choose
\begin{equation}\label{eq:digit-alphabet}
M=(d+1)^{h+1},\qquad
S=\text{the least power of two at least }4M^2.
\end{equation}
The bad event in \eqref{eq:local-one-sweep} involves only fresh digits
from the current sweep. Its conditional probability is at most
$M/S\le1/(4M)$. With $\beta=1-S^{-h}$, choose the smallest positive
integer $p$ satisfying the rational test
\begin{equation}\label{eq:moment-power}
\beta^p\le\frac1{4M}.
\end{equation}
Consequently,
\[
\E\bigl[\kappa_z(s)^p\mid\text{earlier sweeps}\bigr]
\le\frac1{4M}+\beta^p\le\frac1{2M}.
\]
This estimate uses all directed-path predecessors in defining the bad
event, so it also covers the predecessor choices made in the one-sweep
expansion. No independence between vertices within a sweep is required.

Choose the smallest positive integer $t$ satisfying
\begin{equation}\label{eq:local-radius}
2^{-t}\le\frac{\alpha\delta^p}{r},\qquad \rho=ht+1.
\end{equation}
These choices are computable: $0<\beta<1$, and both tests compare rational
numbers. Retain radius $\rho$ around the queried set $T$, freezing the
outer boundary as in Algorithm~\ref{alg:finite-digits}.

The widths before sweep $s$ are fixed when we condition on earlier
sweeps. Raising \eqref{eq:local-one-sweep} to the power $p$, bounding
the maximum by a sum, and taking expectations gives
\[
\E\Delta_z(s)^p
\le\frac1{2M}\sum_{u\in B_h(z)}\E\Delta_u(s-1)^p.
\]
All initial widths are at most one and $|B_h(z)|\le M$. Induction
gives $\E\Delta_z(s)^p\le2^{-s}$ for every vertex. At sweep $t$,
Markov's inequality gives
$\Prb(\Delta_z(t)>\delta)\le2^{-t}\delta^{-p}\le\alpha/r$.
A union bound over the at most $r$ queried positions proves the width
guarantee.

Each radius-$\rho$ neighborhood has at most
$1+d+\cdots+d^\rho\le(d+1)^{\rho+1}$ vertices. We may therefore use
\begin{equation}\label{eq:local-size}
b=r(d+1)^{\rho+1},\qquad E=S^{bt}
\end{equation}
as bounds on the retained vertices and enumerated digit assignments.
All these choices depend only on $d,h,\delta,\alpha$.

\section{Calibration of the finite certificates}\label{app:certificates}

We verify the central-interval routine and choose the finite calculation's
parameters. The purpose of the calibration is to ensure that a failed
certificate identifies a coordinate whose short interval gives a high density throughout its
middle half.

\subsection{The central-interval test}

For the one-coordinate list $[A_i,B_i]$, $1\le i\le N$, take $u$ to be
the $N/4$-th upper endpoint in sorted order and $v$ to be the $3N/4$-th
lower endpoint. The alphabet size $S$ is divisible by four, and the queried
coordinate is interior, so $N/4$ is an integer. Return \texttt{FAIL} if
$u\ge v$ or fewer than $N/4$ list intervals lie wholly in $[u,v]$.
Otherwise return $[u,v]$.

At least $N/4$ intervals end at or below $u$, and at least $N/4$ begin
at or above $v$. On success, at least $N/4$ intervals also lie wholly
inside $[u,v]$. Enclosure certifies mass at least $1/4$ in each of the
three regions. The true distribution is continuous and supported on
$(\ell_x,r_x)$, so these masses imply $\ell_x<u<v<r_x$.
The endpoints are dyadic, and sorting and counting finite lists are
deterministic.

\subsection{The width at which certificates succeed}

The graph bounds limit how many coordinates can be comparable with a
queried coordinate. Define
\begin{equation}\label{eq:comparable-bound}
B=(k+1)^{2H+1}.
\end{equation}
In an order-restriction DAG of degree at most $k$ and directed paths of at most
$2H$ vertices, every comparable coordinate lies within undirected distance
$2H$. Thus $B$ bounds the number of other comparable coordinates.
Set
\begin{equation}\label{eq:width-threshold}
w_*=2^{-2kB}.
\end{equation}
This width calibrates the finite calculations. The algorithms test the
computed certificates directly.

\begin{lemma}[When certification succeeds]\label{lem:certificate-success}
Let $D$ be a canonical order-restriction DAG with dyadic interval bounds,
$V(D)>0$, degree at most $k$, and directed paths of at most $2H$ vertices.
If any coordinate involved in a comparison has interval width at
least $w_*$, comparison certification succeeds. If $W_x\ge w_*$, then
\textnormal{\texttt{CentralInterval}}$(D,x)$ succeeds.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:certificate-success}]
Calibrate both routines using
Theorem~\ref{thm:local} with
\begin{equation}\label{eq:estimator-coupling-parameters}
d=k,\qquad h=2H,\qquad
\alpha=\frac\eta2,\qquad
\delta=\frac{\eta w_*}{8(B+1)}.
\end{equation}
These parameters are fixed for the interaction. They do not depend on
the queried widths.

Suppose one queried coordinate $x$ has $W_x\ge w_*$.
If the computed intervals overlap and both have width at most $\delta$,
the enclosed positions differ by at most $2\delta$.
Lemma~\ref{lem:gap} therefore bounds the unresolved fraction by
\[
1-p-q\le\alpha+\Prb(|X_x-X_y|\le2\delta)
\le\alpha+\frac{4(B+1)\delta}{w_*}=\eta.
\]
Thus $\max(p,q)\ge(1-\eta)/2>1/2-\eta$, so comparison certification
succeeds. For a threshold $c$, an unresolved interval contains $c$.
If its width is at most $\delta$, its enclosed position is within
$\delta$ of $c$, giving the stronger bound
\begin{equation}\label{eq:threshold-unresolved}
\alpha+\frac{2(B+1)\delta}{w_*}=\frac{3\eta}{4}.
\end{equation}

It remains to show that \texttt{CentralInterval} succeeds when
$W_x\ge w_*$. By \eqref{eq:threshold-unresolved}, at most a fraction
$\tau=3\eta/4$ of its intervals contain any fixed real number.
This bound applies in particular to the selected endpoints $u$ and $v$.
An interval extending below $u$ either ends strictly below $u$ or
contains $u$. By the rank defining $u$, fewer than $N/4$ intervals end
strictly below it. Thus at most $(1/4+\tau)N$ intervals extend below $u$.
Similarly, at most $N/4$ intervals begin strictly above $v$, so at most
$(1/4+\tau)N$ extend above $v$.

At least $(1/2-2\tau)N\ge N/4$ intervals therefore lie wholly inside
$[u,v]$, since $\eta<1/32$. Enclosure gives this interval mass at least
$1/4$. Continuity forces $u<v$, so both success tests pass.
\end{proof}

\section{Selection guarantees and state updates}\label{app:execution}

\subsection{Rounding an anchor}\label{sec:median-search}
For a nondegenerate closed interval $J=[u,v]\subset(0,1)$, choose the
largest power-of-two spacing $h$ no greater than its length. The routine
\texttt{RoundUp} rounds $u$ up to a multiple of $h$:
\begin{equation}\label{eq:round-up}
h=2^{-r},\qquad h\le|J|<2h,\qquad
c=h\ceil{u/h}.
\end{equation}

\begin{lemma}[Rounding to a binary fraction]\label{lem:rounding}
The value $c$ returned by \textnormal{\texttt{RoundUp}}$(J)$ belongs to $J$.
Writing $c=(2i+1)/2^{m+1}$ in reduced form, it satisfies
\begin{equation}\label{eq:rounding-length}
|J|<2^{-m}.
\end{equation}
\end{lemma}
\begin{proof}
The rounded value obeys $u\le c<u+h\le v$, so $c\in J$.
The choice of spacing gives $h\le|J|<2h$.
Reduction of the fraction cannot increase its denominator, so
$m+1\le r$ and $|J|<2h\le2^{-m}$.
\end{proof}

\begin{proof}[Proof of Lemmas~\ref{lem:local-routines} and~\ref{lem:anchor-selection}]
The interval comparisons in Appendix~\ref{sec:oracle} certify lower
probability bounds. If the larger bound is at least $1/2-\eta$,
\texttt{Select} returns its answer, breaking a tie in favor of the
first queried label. On failure it rounds in the middle half of a
queried coordinate's interval. For \texttt{ChooseAnchor}, a successful
central test supplies the interval to round. On failure it too rounds
in the middle half.

For a successful central test, Lemma~\ref{lem:central-density} gives
$f_x(c)\ge 1/(16|J|)$. By Lemma~\ref{lem:rounding}, $\log f_x(c)>m-4$. For either type of failed test,
Lemma~\ref{lem:certificate-success} gives $W_x<w_*=2^{-2kB}$ for the
selected coordinate. Write $L=\log(1/W_x)>2kB$. The density estimate
\eqref{eq:fiber-lower} gives $\log f_x(c)\ge L-2B>k$ throughout the middle half.
That interval has length $W_x/2$, so $m<L+1$ by
Lemma~\ref{lem:rounding}. Thus
\[
\log f_x(c)\ge L-2B>(1-1/k)L>(1-1/k)m-4.
\]
Both intervals used for rounding lie strictly inside the coordinate's
range.
\end{proof}

\subsection{Refinement and child admission}

\begin{proof}[Proof of Lemma~\ref{lem:section-volume}]
By \eqref{eq:restriction-volume}, restriction multiplies the parent
volume by $f_x(c)$. Inserting the isolated vertex into the child replaces
$K_u$ by $K_u\times(0,1)$, which has the same volume. The ratio of the
products is therefore $f_x(c)$.
\end{proof}

\begin{lemma}[Refinement and child admission]\label{lem:admission}
Suppose the state represents only orders consistent with the transcript
and every node has positive feasible volume. An interior refinement
preserves both properties.
\end{lemma}
\begin{proof}
Take feasible positions representing any order after the move. Remove
the fresh coordinate of $x$ from the child and restore $X_x=c$ in the
parent. The parent positions satisfy the old inequalities by construction.
Keeping the other coordinates fixed, we can perturb $X_x$ slightly to
either side of $c$, since its inequalities are strict. These two old
orders place $x$ immediately before and immediately after the child
block. Both respect the transcript, so it contains no comparison between
$x$ and an item in the block. In the new order, $x$ can occur anywhere
inside that block, with its order relative to all outside items preserved.
For a new child the block was empty, and the same argument places $x$
at its former parent position. Positivity follows from
Lemma~\ref{lem:interior} and the refinement identity.
\end{proof}

A refinement can change which orders the state represents. For instance,
a move into an existing child allows interleavings inside that child
that were previously excluded. The invariant concerns consistency with
the transcript.

\subsection{Restoring the graph bounds}

\begin{lemma}[One-arc repair]\label{lem:restoration}
Suppose all node graphs have degree below $k$ and directed paths with
fewer than $H$ vertices before an answer is recorded. Recording the
answer and executing \textnormal{\texttt{Repair}} restores these bounds.
During this operation, degrees are at most $k$ and directed paths have
fewer than $2H$ vertices.
\end{lemma}
\begin{proof}
An answer involving an anchor adds only an interval bound. An answer
between free items adds at most one arc, say $x\to y$. Its certified
positive probability ensures that the resulting region is nonempty,
so the arc cannot create a directed cycle. Only $x$ and $y$ can reach
degree $k$. Every new path consists of two old paths joined by this arc,
so it has fewer than $2H$ vertices.

If an $H$-vertex path now exists, it must contain $x\to y$. Refining
its entire vertex set removes both endpoints. Otherwise a degree repair
removes an endpoint that has reached degree $k$. Either repair deletes
the new arc; the remaining parent DAG is a subgraph of the previously
valid DAG. Each child receives only isolated vertices, so its bounds
remain valid too. If neither violation occurs, no repair is needed.
\end{proof}

\subsection{Consistency and termination}

\begin{proof}[Proof of Proposition~\ref{prop:legality}]
Initially every node has positive volume, every order is represented,
and the strict node graph bounds hold. We induct over completed calls
and, within each call, over its changes to the state.

Before answering, a refinement deletes one vertex and adds an isolated
vertex to a child, so the strict DAG bounds continue to hold. The anchor
routine returns an interior position, as proved in
Lemma~\ref{lem:local-routines}. Lemma~\ref{lem:admission}
preserves positive node volumes and consistency with the transcript.
Normalization preserves the represented region by
Lemma~\ref{lem:normalization}.

If the queried labels lie in different child subtrees, their anchors
determine the answer in every represented order. Otherwise, the
answer guarantee in Lemma~\ref{lem:local-routines} ensures that the chosen answer retains at least
$1/2-\eta>0$ of its node's volume. Recording its arc or interval bound
therefore preserves positive volume and makes the answer true in every
represented order. A new arc cannot create a cycle, since that would
make the region empty. Normalization preserves this updated region.
The transcript is then extended by the chosen answer.

During the subsequent repair, the temporary DAG bounds follow from
Lemma~\ref{lem:restoration}, and Lemma~\ref{lem:anchor-selection}
supplies interior anchors. Each move again preserves positive volume
and the transcript by Lemma~\ref{lem:admission}. This applies to every
vertex of a selected path, including those whose incident arcs were
removed earlier in the batch. The full batch is completed, and
Lemma~\ref{lem:restoration} restores the strict bounds for the next call.

The finite certificate calculations and the explicit rounding rule
terminate. Before answering, only queried labels can move. After a
move, the label has an isolated coordinate with interval $(0,1)$. Further
refinements leave it isolated with the same interval, so its density
remains one. A second move would therefore have gain zero, contradicting
the failed-certification gain guarantee. Thus there are at most two
such moves. A repair makes at most $n$ further moves,
so every call terminates with at most $n+2$ refinements.
All analytic guarantees used here apply to arbitrary positive-volume
regions with the stated DAG bounds, independently of the interaction
history.
\end{proof}

\section{Exact arithmetic and the stored state}\label{app:arithmetic}

The budget $E_k\le n$ bounds the number of digit assignments and their
length. We verify that it also bounds their bit cost, and that the
adversary's data structure remains of polynomial size during the first
$Q(n)$ comparisons.
Computation is measured on a fixed deterministic multitape Turing
machine, with integers represented in binary.

Write $S_k$ for the number of digit choices, $t_k$ for the number of
sweeps, and $b_k$ for the bound on retained vertices in
\eqref{eq:local-size}, with the parameters chosen in
Appendix~\ref{app:certificates}. The enumeration bound is
\begin{equation}\label{eq:enumeration-budget}
E_k=S_k^{b_k t_k}.
\end{equation}

\subsection{Precision in the interval calculation}\label{sec:digit-arithmetic}

Suppose the stored endpoints have at most $\Lambda$ fractional binary
digits. An update takes maxima and minima, forms an integer linear
combination, and divides by the power of two $S$. It therefore adds at
most $\log S$ fractional digits. If there are $b'$ interior vertices,
each endpoint calculation makes $b't$ updates. The two calculations share
digits but use their own values, so the precision in either is at most
\begin{equation}\label{eq:digit-precision}
\Lambda+b't\log S\le\Lambda+\log E.
\end{equation}
This proves the precision claim of Theorem~\ref{thm:local}. All computed
positions remain in $[0,1]$, so their integer numerators need at most one
additional bit. Digits and counts have at most $\log S$ and $\log E+1$
bits, respectively.

\subsection{Precision of new anchors}

If a nondegenerate interval has dyadic endpoints with at most $F$
fractional digits, its length is at least $2^{-F}$. The rounding rule
of Lemma~\ref{lem:rounding} therefore uses a grid exponent at most $F$,
and its anchor has at most $F$ fractional digits.

For a certified central interval, \eqref{eq:digit-precision} gives
$F\le\Lambda+\log E_k$. Forming the middle half of a stored interval
gives endpoints with at most $\Lambda+2$ digits. Since $E_k\ge4$, both
choices produce anchors with at most $\Lambda+\log E_k$ digits. This
also covers the direct middle-half choice after a failed comparison
certificate. The update of neighboring bounds and
\texttt{Normalize} take maxima and minima of existing endpoints and the
chosen anchor, adding no precision.

All initial endpoints are $0$ or $1$. After $P$ refinements, induction
therefore gives $\Lambda\le P\log E_k$. By
Lemma~\ref{lem:rare-refinements}, the first $Q(n)$ completed calls to
\texttt{Compare} account for $O(Q(n)/k)$ refinements. An unfinished call
adds at most $n+2$ by Proposition~\ref{prop:legality}. Thus, during these
first $Q(n)$ calls,
\begin{equation}\label{eq:refinement-runtime}
P=O\bigl(Q(n)/k+n\bigr),
\end{equation}
and consequently
\begin{equation}\label{eq:precision}
\Lambda\le P\log E_k=O(n\log^2 n).
\end{equation}
Temporary endpoints in the next calculation add at most another
$\log E_k$ digits.

\subsection{Inventory and work per call}

Each refinement creates at most one node in the adversary's tree. There are thus
at most $P+1$ nodes, $n$ item records, and at most $P$ stored child anchors.
An item belongs to exactly one node graph, so their total numbers of
vertices and arcs are at most $n$ and $n^2$, respectively. The recorded
prefix contains at most $Q(n)$ comparisons. Labels, pointers, depths,
and counters have polynomial length, as do all dyadic endpoints by
\eqref{eq:precision}.

For one certificate, the algorithm enumerates at most $E_k\le n$ digit
assignments. Each assignment uses two endpoint calculations, each with
at most $b_k t_k\le\log E_k\le\log n$ updates. The boundary vertices
remain fixed. Maxima, minima, integer multiplication, and division by
powers of two operate on polynomially many bits. Central certification
sorts at most $n$ lower and upper endpoints and counts the intervals
inside its candidate. Rounding computes a grid exponent and a ceiling
using the same bounded-precision integers. Standard binary arithmetic
therefore gives a fixed polynomial bound for each operation.

Before selecting an answer, a call makes at most two failure refinements
and three calls to \texttt{Select}. Failure refinements use the middle
half directly. After recording the answer, the single structural repair
makes at most $n$ refinements and hence at most $n$ calls to
\texttt{ChooseAnchor}.

The remaining work is polynomial in the stored graph size. Topological
passes normalize intervals and compute directed-path lengths. A finite
graph search finds each retained neighborhood; it stops when either the
prescribed radius or all available vertices have been reached. Routing
uses the adversary's tree, and deterministic choices can be made by scanning
labels. At the horizon, topologically sorting the bounded transcript DAG
produces the fixed ranks for all later answers. Thus the bit-operation
bound has a fixed exponent, independent of $k$ and of the number of
queries already answered.

\section{Parameter reference}\label{app:parameters}

Table~\ref{tab:parameters} collects the parameters of the adversary and its
analysis. The last two columns
distinguish where a parameter's role is introduced from where its value
is chosen and explained. All choices are fixed before the first query.
Appendix~\ref{app:coupling} gives explicit choices for the digit alphabet,
number of sweeps, and neighborhood radius in the local enclosure theorem.

\begin{center}
\begin{minipage}{\linewidth}
\captionsetup{hypcap=false}
\captionof{table}{Parameters and their roles. References lead to the explanations in the text.}
\label{tab:parameters}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}p{.07\linewidth}p{.21\linewidth}p{.37\linewidth}p{.12\linewidth}p{.12\linewidth}@{}}
\toprule
Symbol & Value & Role & Introduced & Choice\\
\midrule
$k$ & Integer, $k\ge64$ & Repair a vertex that reaches this degree after an answer. & \S\ref{sec:comparison} & \S\ref{sec:potential}\\
$H$ & $2^k$ & Number of vertices refined in a selected directed path. & \S\ref{sec:repairs} & \S\ref{sec:repairs}\\
$B$ & $(k+1)^{2H+1}$ & Bounds the number of other vertices comparable with one vertex in its node graph. & App.~\ref{app:certificates} & App.~\ref{app:certificates}\\
$w_*$ & $2^{-2kB}$ & Calibrates the finite calculations: a coordinate of at least this width guarantees certification. & App.~\ref{app:certificates} & App.~\ref{app:certificates}\\
$\eta$ & $1/(100k)$ & Error in the retained fraction, abbreviated in the comparison-count proof. & \S\ref{sec:rare-refinements} & \S\ref{sec:selection}\\
$Q(n)$ & $n\ceil{\log n}$ & Number of answers before switching to a fixed consistent order. & \S\ref{sec:operation-properties} & \S\ref{sec:comparison}\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

\section{Proofs of the consequences}\label{app:consequences}

\subsection{Producing a target order}

\begin{proof}[Proof of Corollary~\ref{cor:production}]
A successful output assigns each key to one slot of $R$. Every total
order satisfying the transcript must respect this assignment, so
$T_q\le e(R)$. For all sufficiently large $n$, apply
Theorem~\ref{thm:fixed-stage} with the parameter $k=k(n)$ selected in
Section~\ref{sec:parameter-selection}. It gives
\[
q\ge\frac{I(R)}{1+\delta_{k(n)}}=(1-o(1))I(R),
\]
since $k(n)\to\infty$ and $\delta_k=O(\log k/k)$. The $o(1)$ term
depends only on $n$, so the bound is uniform over all targets $R$.
\end{proof}

\subsection{A compatible partition into layers}

The reduction for an initial partial order needs an ordered partition
whose layers retain many permutations. Cardinal et al.'s construction gives such a partition.

\begin{lemma}[Weak-order extension]\label{lem:weak-order-extension}
Given a partial order $P$ on $n$ elements, one can deterministically
construct in polynomial time a weak order $W$ extending $P$ such that
\[
\log e(W)\ge\log e(P)-C_0 n\log\log n
\]
for an absolute constant $C_0$.
\end{lemma}
\begin{proof}
Cardinal et al.~\cite[Section~3, Lemmas~1 and~3]{cardinal-production}
construct $W$ in polynomial time with
\[
I(W)\le I(P)+2n\log\bigl(I(P)/n+1\bigr)+O(n).
\]
Since $I(P)\le\log(n!)\le n\log n$, the extra term is
$O(n\log\log n)$. Substitute
$I(W)-I(P)=\log e(P)-\log e(W)$.
For two elements, take $W=P$.
\end{proof}

An arbitrary partition into antichains need not admit a compatible layer
order. For example, the relations $a<b$ and $c<d$ permit the antichains
$\{a,d\}$ and $\{b,c\}$, but require opposite orders between them.
Lemma~\ref{lem:weak-order-extension} supplies both the partition and a
layer order respecting all initial relations.

\begin{proof}[Proof of Corollary~\ref{cor:initial-poset}]
Construct $W$ using Lemma~\ref{lem:weak-order-extension}, and let its
layers have sizes $m_1,\ldots,m_t$. Choose $k=k(n)$ once, using the full
input size. Within every layer of size at least two, run a copy of the
ordinary adversary with these parameters and its local horizon
$Q(m_i)=m_i\ceil{\log m_i}$. A singleton needs no comparisons. Answer
comparisons between layers from their fixed order.

Each local transcript has a consistent total order. Concatenating these
orders gives a linear extension of $W$ and hence of $P$, proving legality.
At termination, each layer must have a unique possible order: two possible
orders in one layer, combined with the same orders in the others, would
give two global orders consistent with the full transcript.

Let $q_i$ count comparisons within layer $i$. Theorem~\ref{thm:fixed-stage}
applies to the local transcript with $T_{q_i}=1$ and gives
\[
q_i\ge\frac{\log(m_i!)}{1+\delta_k}.
\]
The inequality also holds for a singleton. Since $\sum_i m_i=n$ and
$e(W)=\prod_i m_i!$, summing gives
\begin{align*}
q\ge\sum_i q_i
&\ge\frac{\log e(W)}{1+\delta_k}\\
&\ge\frac{\log e(P)-C_0 n\log\log n}{1+\delta_k}.
\end{align*}
As $k(n)\to\infty$, this implies the stated bound, uniformly over $P$.

The common choice of $k(n)$ is essential to this estimate: each layer
has the same $\delta_k$, even when its size stays small.
It also preserves polynomial time in $n$. Each finite calculation
enumerates at most $E_k\le n$ assignments. Across all layers, the horizons
sum to at most $n\ceil{\log n}$, and the refinement and precision bounds
of Section~\ref{sec:runtime} apply with the ambient size $n$.
The construction of $W$ is polynomial-time as well. For the finitely
many sizes at which no tuple qualifies, use a fixed topological order of
$P$.
\end{proof}

\subsection{Amplifying a constant-factor estimate}
\label{app:counting-amplification}

Suppose a deterministic polynomial-time algorithm estimates $V(D)>0$
within a fixed factor $C>1$. Let $D^{(k)}$ be the disjoint union of $k$
copies of the order-restriction DAG $D$, each with the same interval
bounds. Its feasible region is a Cartesian product, so
\[
V(D^{(k)})=V(D)^k.
\]
A factor-$C$ estimate for this volume, followed by a $k$th root, estimates
$V(D)$ within a factor $C^{1/k}$. Taking $k=O(1/\varepsilon)$ makes this
factor at most $1+\varepsilon/4$. Computing the root to relative error at
most $\varepsilon/4$ then gives relative error at most $\varepsilon$.
The expanded input and the required rational arithmetic have size
polynomial in the original input length and $1/\varepsilon$.
Disjoint union preserves both the maximum degree and the directed-path
bound, so the argument applies to each fixed-$d,h$ class.

For linear-extension counts, if $Q$ is the disjoint union of $k$ copies
of an $n$-element partial order $P$, then
\[
e(Q)=\frac{(kn)!}{(n!)^k}\,e(P)^k.
\]
Choose a linear extension within each copy and then interleave the
copies, giving the displayed multinomial factor. Divide a factor-$C$
estimate for $e(Q)$ by this explicitly computable factor before taking
the root. The factorials have $O(kn\log(kn))$ bits, so the same
polynomial-time conclusion holds. In particular, a deterministic PTAS,
run at any fixed sufficiently small error, would already yield an
FPTAS.

\subsection{From approximate counting to an adversary}
\label{app:counting-adversary}

Suppose a deterministic FPTAS for $e(P)$ is available. For an unresolved
comparison, let $a,b$ be the positive numbers of extensions consistent
with its two answers. Estimate both counts to relative error at most
$\eta=1/n$ and choose the larger estimate. If the chosen branch has
count $a$, then $(1+\eta)a\ge(1-\eta)b$, and hence
\[
a\ge\frac{1-\eta}{2}(a+b).
\]
Already determined comparisons lose no extensions. Starting from any
supplied $P$, after $q$ answers at least
$e(P)((1-\eta)/2)^q$ extensions remain. A correct sorter can terminate
only when this number is at most one, so
\[
q\ge\frac{\log e(P)}{1-\log(1-1/n)}
  =(1-O(1/n))\log e(P).
\]
The approximation calls use polynomial time, and every chosen answer
is legal. This proves the claimed implication uniformly over $P$.

\subsection{Sampling linear extensions}\label{app:exact-sampling}

\begin{proof}[Proof of Corollary~\ref{cor:exact-sampling}]
All asymptotic constants in this proof may depend on the fixed parameters
$d,h$.
Give every vertex the interval $(0,1)$, and choose $S,p$ as in
\eqref{eq:digit-alphabet}--\eqref{eq:moment-power}. We use coupling from
the past~\cite{propp-wilson}, stopping when all coordinate orders are
certified, as in Huber's sampler~\cite{huber-sampling}.

Fix a topological order. For each negative integer $s$, let $F_s$ be a
full sweep of \eqref{eq:digit-update}, using independent uniform digits
at every vertex. Retain each digit once generated. For a horizon $t$,
apply $F_{-t},\ldots,F_{-1}$ in that order to the all-zero and all-one
vectors, obtaining $A(t),B(t)$. A larger horizon prepends older sweeps
and replays the entire history, without changing any previously used
digit.

Each sweep is increasing and preserves the closed feasible region.
Consequently,
\[
A(t)\le A(t+1)\le B(t+1)\le B(t).
\]
Appendix~\ref{app:coupling} gives
$\E(B_x(t)-A_x(t))^p\le2^{-t}$ for every coordinate $x$.
Together with nesting, this implies that both vectors converge almost
surely to a common limit $Z$. To identify its law, take $U$ uniformly
distributed on $K(D)$, independently of the digit history. Applying the
same $t$ sweeps to $U$ gives a uniform point $Y(t)$, since each sweep
preserves the uniform law after averaging its digits
(Appendix~\ref{sec:oracle}). Monotonicity gives
$A(t)\le Y(t)\le B(t)$, so $Y(t)\to Z$ almost surely. Thus $Z$ is
uniform on $K(D)$; it is used only in the proof.

Start with $t_0=\ceil{\log(n+1)}$ and double the horizon until the
intervals $[A_x(t),B_x(t)]$ are pairwise disjoint. Sort their lower
endpoints and check that each upper endpoint is strictly below the next
lower endpoint. At termination, return this order. It equals the order
of $Z$, which is a uniform linear extension: every compatible
permutation occupies a simplex of volume $1/n!$. Since $Z$ has distinct
coordinates almost surely and the widths vanish, the algorithm
terminates almost surely. The stopping rule therefore introduces no
bias.

For the running time, the sorted coordinates of $Z$ have the
order-statistic distribution of $n$ independent uniform points on
$(0,1)$. Indeed, conditioning those points on their relative permutation
being a linear extension leaves their sorted values unchanged. A union
bound gives
\[
\Prb\bigl(\min_{x\ne y}|Z_x-Z_y|\le2\delta\bigr)
\le2n(n-1)\delta.
\]
If every width is at most $\delta$ and every coordinate gap exceeds
$2\delta$, the enclosing intervals are disjoint. Markov's inequality
and a union bound therefore give
\[
\Prb(\text{failure at horizon }t)
\le n2^{-t}\delta^{-p}+2n(n-1)\delta.
\]
Taking $\delta=2^{-t/(p+1)}$ yields
\begin{equation}\label{eq:exact-sampling-tail}
\Prb(\text{failure at horizon }t)
\le(2n^2-n)2^{-t/(p+1)}.
\end{equation}
Summing this tail over doubled horizons shows that the final horizon
$T$ satisfies $\E T=O(\log n)$ and
$\E T^2=O(\log^2 n)$.

A topological order and incoming and outgoing adjacency lists take
$O(n)$ operations to prepare. Each stage uses $O(nt)$
arithmetic operations, including the $O(n\log n)$ comparisons needed
to sort the intervals, since $t\ge t_0\ge\log n$. Summing over doubled
horizons gives $O(nT)$ operations. Each digit uses exactly
$\log S$ fair bits, and retaining the history uses only $nT\log S$
bits in total. This proves both expected bounds.

All computed endpoints are exact dyadic rationals. After $t$ sweeps they
have at most $ht\log S$ fractional bits: within one sweep a new value
can depend on earlier updates only along a predecessor path of at most
$h$ vertices, and each update adds at most $\log S$ bits. Thus the
expected bit cost of the arithmetic is $O(n\log^2 n)$ in a
random-access model, by summing $O(nt^2)$ over the stages and
using the bound on $\E T^2$.
\end{proof}

\clearpage
\pagestyle{maintext}


\begin{thebibliography}{10}

\bibitem{knuth}
Donald E. Knuth.
\emph{The Art of Computer Programming, Volume 3: Sorting and Searching.}
Second edition, Addison-Wesley, 1998.
\href{https://www.informit.com/store/art-of-computer-programming-volume-3-sorting-and-searching-9780201896855}{Publisher's page}.

\bibitem{fredman}
Michael L. Fredman.
\emph{How good is the information theory bound in sorting?}
Theoretical Computer Science 1(4), 355--361, 1976.
\href{https://doi.org/10.1016/0304-3975(76)90078-5}{doi:10.1016/0304-3975(76)90078-5}.

\bibitem{atallah}
Mikhail J. Atallah and S. Rao Kosaraju.
\emph{An adversary-based lower bound for sorting.}
Information Processing Letters 13(2), 55--57, 1981.

\bibitem{borodin}
Allan Borodin, Leonidas J. Guibas, Nancy A. Lynch, and Andrew C. Yao.
\emph{Efficient searching using partial ordering.}
Information Processing Letters 12(2), 71--75, 1981.
\href{https://doi.org/10.1016/0020-0190(81)90005-3}{doi:10.1016/0020-0190(81)90005-3}.

\bibitem{richards}
Dana Richards and Pravin M. Vaidya.
\emph{On the distribution of comparisons in sorting algorithms.}
BIT 28, 764--774, 1988.
\href{https://lic225.github.io/vaidya/sorting_BIT88.pdf}{Authors' paper}.

\bibitem{brodal}
Gerth St{\o}lting Brodal, Shiva Chaudhuri, and Jaikumar Radhakrishnan.
\emph{The randomized complexity of maintaining the minimum.}
Nordic Journal of Computing 3(4), 337--351, 1996.
\href{https://www.brics.dk/RS/96/40/BRICS-RS-96-40.pdf}{Authors' report, BRICS RS-96-40}.


\bibitem{kzz-min}
Haim Kaplan, Or Zamir, and Uri Zwick.
\emph{The amortized cost of finding the minimum.}
Proceedings of the Twenty-Sixth Annual ACM--SIAM Symposium on Discrete Algorithms
(SODA), 757--768, 2015. Published online 22 December 2014.
\href{https://doi.org/10.1137/1.9781611973730.51}{doi:10.1137/1.9781611973730.51}.
\href{https://zamir.prof/pub/FindMin_OrZamir.pdf}{Authors' paper}.

\bibitem{kzz}
Haim Kaplan, Or Zamir, and Uri Zwick.
\emph{A sort of an adversary.}
Proceedings of the Thirtieth Annual ACM--SIAM Symposium on Discrete Algorithms
(SODA), 1291--1310, 2019.
\href{https://doi.org/10.1137/1.9781611975482.79}{doi:10.1137/1.9781611975482.79}.

\bibitem{stanley}
Richard P. Stanley.
\emph{Two poset polytopes.}
Discrete \& Computational Geometry 1, 9--23, 1986.
\href{https://doi.org/10.1007/BF02187680}{doi:10.1007/BF02187680}.
\href{https://math.mit.edu/~rstan/pubs/pubfiles/66.pdf}{Author's copy}.

\bibitem{brightwell}
Graham Brightwell and Peter Winkler.
\emph{Counting linear extensions.}
Order 8(3), 225--242, 1991.
\href{https://doi.org/10.1007/BF00383444}{doi:10.1007/BF00383444}.

\bibitem{dfk}
Martin Dyer, Alan Frieze, and Ravi Kannan.
\emph{A random polynomial-time algorithm for approximating the volume of convex bodies.}
Journal of the ACM 38(1), 1--17, 1991.
\href{https://doi.org/10.1145/102782.102783}{doi:10.1145/102782.102783}.
\href{https://www.math.cmu.edu/~af1p/Texfiles/oldvolume.pdf}{Authors' manuscript}.

\bibitem{kahn-kim}
Jeff Kahn and Jeong Han Kim.
\emph{Entropy and sorting.}
Journal of Computer and System Sciences 51(3), 390--399, 1995.
\href{https://doi.org/10.1006/jcss.1995.1077}{doi:10.1006/jcss.1995.1077}.


\bibitem{prekopa}
Andr\'as Pr\'ekopa.
\emph{On logarithmic concave measures and functions.}
Acta Scientiarum Mathematicarum 34, 335--343, 1973.
\href{https://acta.bibl.u-szeged.hu/14411/1/math_034_335-343.pdf}{Publisher's paper}.

\bibitem{cardinal-production}
Jean Cardinal, Samuel Fiorini, Gwena\"el Joret, Rapha\"el M. Jungers,
and J. Ian Munro.
\emph{An efficient algorithm for partial order production.}
SIAM Journal on Computing 39(7), 2927--2940, 2010.
\href{https://doi.org/10.1137/090759860}{doi:10.1137/090759860}.
\href{https://arxiv.org/abs/0811.2572}{Authors' manuscript}.

\bibitem{imprecise-points}
Ivor van der Hoog, Irina Kostitsyna, Maarten L\"offler, and Bettina Speckmann.
\emph{Preprocessing ambiguous imprecise points.}
35th International Symposium on Computational Geometry (SoCG),
LIPIcs 129, 42:1--42:16, 2019.
\href{https://doi.org/10.4230/LIPIcs.SoCG.2019.42}{doi:10.4230/LIPIcs.SoCG.2019.42}.

\bibitem{interval-orders}
Ivor van der Hoog, Irina Kostitsyna, Maarten L\"offler, and Bettina Speckmann.
\emph{Sorting under partial (interval order) information.}
Journal of Computational Geometry 15(1), 143--171, 2024.
\href{https://doi.org/10.20382/jocg.v15i1a6}{doi:10.20382/jocg.v15i1a6}.


\bibitem{marked-order-polytopes}
Federico Ardila, Thomas Bliem, and Dido Salazar.
\emph{Gelfand--Tsetlin polytopes and Feigin--Fourier--Littelmann--Vinberg
polytopes as marked poset polytopes.}
Journal of Combinatorial Theory, Series A 118(8), 2454--2462, 2011.
\href{https://doi.org/10.1016/j.jcta.2011.06.004}{doi:10.1016/j.jcta.2011.06.004}.
\href{https://arxiv.org/abs/1008.2365}{arXiv:1008.2365}.

\bibitem{bencs-regts-volume}
Ferenc Bencs and Guus Regts.
\emph{Approximating the volume of a truncated relaxation of the independence polytope.}
Discrete \& Computational Geometry 76, 508--525, 2026.
\href{https://doi.org/10.1007/s00454-026-00824-y}{doi:10.1007/s00454-026-00824-y}.

\bibitem{chan-pak-survey}
Swee Hong Chan and Igor Pak.
\emph{Linear extensions of finite posets.}
EMS Surveys in Mathematical Sciences, published online 17 March 2025.
\href{https://doi.org/10.4171/EMSS/97}{doi:10.4171/EMSS/97}.
\href{https://www.math.ucla.edu/~pak/papers/LEsurvey11.pdf}{Authors' manuscript}.

\bibitem{talvitie-counting}
Topi Talvitie, Kustaa Kangas, Teppo Niinim\"aki, and Mikko Koivisto.
\emph{A scalable scheme for counting linear extensions.}
Proceedings of the Twenty-Seventh International Joint Conference on
Artificial Intelligence (IJCAI), 5119--5125, 2018.
\href{https://www.ijcai.org/proceedings/2018/710}{Publisher's page}.
\href{https://ijcai.org/proceedings/2018/0710.pdf}{Authors' paper}.

\bibitem{haeupler-sorting}
Bernhard Haeupler, Richard Hlad\'ik, John Iacono, V\'aclav Rozho\v{n},
Robert E. Tarjan, and Jakub T\v{e}tek.
\emph{Fast and simple sorting using partial information.}
Proceedings of the Thirty-Sixth Annual ACM--SIAM Symposium on Discrete
Algorithms (SODA), 2025.
\href{https://doi.org/10.1137/1.9781611978322.134}{doi:10.1137/1.9781611978322.134}.
\href{https://arxiv.org/abs/2404.04552}{Authors' manuscript}.

\bibitem{rutschmann-sorting}
Daniel Rutschmann.
\emph{Sorting under partial information with optimal preprocessing time
via unified bound heaps.}
Preprint, 2026. To appear at FOCS 2026.
\href{https://arxiv.org/abs/2604.12653}{arXiv:2604.12653}.

\bibitem{huber-sampling}
Mark Huber.
\emph{Near-linear time simulation of linear extensions of a height-2
poset with bounded interaction.}
Chicago Journal of Theoretical Computer Science 2014, Article 3, 1--16.
\href{https://doi.org/10.4086/cjtcs.2014.003}{doi:10.4086/cjtcs.2014.003}.

\bibitem{propp-wilson}
James G. Propp and David B. Wilson.
\emph{Exact sampling with coupled Markov chains and applications to
statistical mechanics.}
Random Structures \& Algorithms 9(1--2), 223--252, 1996.
\href{https://www.stat.berkeley.edu/~aldous/206-RWG/RWGpapers/propp_wilson.pdf}{Authors' paper}.

\end{thebibliography}
\end{document}